\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,footskip=13mm]{geometry}
\usepackage[english]{babel}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Superlinear growth of the blocking number of planar point sets},
  pdfsubject={Discrete geometry and point-line incidences}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\members}{\mathcal D}
\newcommand{\mass}{\mathfrak m}
\newcommand{\boxR}{\mathcal B_R}
\newcommand{\lin}{\mathsf L}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\Addresses}{%
  \par\bigskip
  \noindent\begin{minipage}{\linewidth}
    \footnotesize\raggedright
   
    \textsc{Zhiqiang Xu}\par
    State Key Laboratory of Mathematical Sciences, Academy of Mathematics
    and Systems Science, Chinese Academy of Sciences, Beijing 100190, China\par
    School of Mathematical Sciences, University of Chinese Academy of Sciences,
    Beijing 100049, China\par
    \textit{E-mail address}: \href{mailto:xuzq@lsec.cc.ac.cn}{\texttt{xuzq@lsec.cc.ac.cn}}
  \end{minipage}\par
}
\allowdisplaybreaks[2]
\title{\bfseries Superlinear growth of the blocking number\\of planar point sets}
\author{Zhiqiang Xu}
\date{}
\begin{document}
\maketitle
\vspace{-2.8em}
\begin{abstract}
Let \(b(n)\) be the least number of additional points needed to meet every
open segment determined by some set of \(n\) points in the plane with no three collinear.
We prove that \(b(n)/n\) tends to infinity.
The main step is an inverse theorem for selected collinear triples on distinct lines.
Each triple has two red vertices and one blue vertex. We assume that no three
red vertices are collinear and impose no restriction on blue collinearities.
At positive quadratic density, a single irreducible conic or cubic contains
both red vertices of a positive proportion of the triples.
The proof adapts the method of Sarkar and uses his rigidity results.
Counting overlaps only at red vertices allows the curve to be a conic.
A modification of the projection argument deals with long lines of blue points.
The curve supplies a large subset in convex position, where a weighted
count of chords gives the required contradiction.
\end{abstract}

\section{The blocking problem}

For distinct points \(p,q\) of the real plane \(\RR^2\), write
\[
       (p,q)=\{(1-t)p+tq:0<t<1\}.
\]
Given a finite set \(P\subset\RR^2\), we say that a finite set
\(Q\subset\RR^2\setminus P\) \emph{blocks} \(P\) if
\(Q\cap(p,q)\ne\varnothing\) for all distinct \(p,q\in P\).
Write \(b(P)\) for the minimum size of such a set \(Q\).
A point set is in \emph{general position} if no three of its points are collinear.
For integers \(n\ge2\), let
\[
 b(n)=\min\{b(P): |P|=n,\ P\text{ is in general position}\}.
\]
For a set in general position the midpoints of its pairs form a blocking set.
P\'or and Wood stated the following conjecture in \cite[Conjecture~3]{PW}.

\begin{theorem}\label{thm:main}
For every \(C>0\) there is an integer \(n_0(C)\) such that
\(b(n)>Cn\) for every \(n\ge n_0(C)\). Equivalently,
\[
                   \lim_{n\to\infty}\frac{b(n)}n=+\infty .
\]
\end{theorem}

\subsection{How the proof works}

Suppose that at most a fixed multiple of \(n\) blockers suffice.
Colour the given points red and the blockers blue. Split the red points
as evenly as possible into two groups. For each pair across the split,
choose one blue point on the open segment. We obtain about \(n^2/4\)
collinear triples on distinct lines. The key is to show that a single
conic or cubic contains both red endpoints of a positive fraction of
these triples. It then contains a positive fraction of the red points.
One short convex arc suffices to finish the proof. On that arc a blocker
meeting many chords can meet only long chords, so weighting each chord
by the reciprocal of its length in the cyclic order gives a contradiction.

\step{How to find the curve}
Certain finite patterns of triples, called grids, force their red
vertices onto a conic or cubic. Ten common red vertices force two
such curves to coincide. This lets us count how much of a family is
explained by one curve using just the triples, even after changing
coordinates. Suppose every group of grids joined in this way accounts
for a vanishing fraction of the triples.

\step{Why look at a small region}
We represent a line by two numbers, the size of the set below it
and the sum of the horizontal coordinates in that set. A geometric counting argument
shows that, near a typical location in this new plane, the same
vanishing estimate survives at smaller scales. A limit around a random
origin lets us study all these scales in one translation-invariant
configuration. We show that its line parameters can be recovered from
the two counts. Rigidity then gives one of two ways to label many local
triples. In both cases a finite argument forces many grids to join,
contradicting the local estimate.

\step{Use of previous work}
This strategy follows Sarkar \cite{Sar}. His Theorem~1.1 assumes a uniform cap
on the total occupancy of each line.
The blockers need satisfy no such bound. We therefore count only red
overlaps, control only red points in the geometric estimates, and allow
arbitrarily large ties when ordering the points in a projection.
Section~\ref{sec:join} verifies the hypotheses of the stationary
results of \cite[Sections~8--10]{Sar}. Section~\ref{sec:rigid} uses
those results up to the construction of the two labellings.
References to that preprint throughout are to version~1.

\subsection{Comparison with earlier bounds}

We write \(O\) or \(\ll\) for an upper bound up to a constant factor,
\(\Omega\) or \(\gg\) for the corresponding lower bound, and
\(\asymp\) when both hold. Constants may depend on fixed parameters,
indicated by subscripts when needed. For \(v>0\), a quantity is \(o(v)\)
if its ratio to \(v\) tends to zero in the specified limit.
All logarithms are natural.

A triangulation gives \(b(n)\ge 2n-3\) \cite[Section~2]{PW}.
Indeed, for \(n\ge3\) and \(h\) hull vertices, counting the sides of
the triangles and using Euler's formula gives \(3n-3-h\) edges.
Their relative interiors are disjoint. The case \(n=2\) is immediate.
Dumitrescu, Pach and T\'oth \cite[Theorem~1]{DPT} obtained
\(b(n)\ge (25/8-o(1))n\).
Sober\'on \cite[Theorem~1]{Sob} subsequently proved
\[
               b(n)\ge \frac{41}{13}n-O\!\left(\frac{n}{\log n}\right).
\]
In the other direction, a construction of Pach gives
\(b(n)\le n\exp(O(\sqrt{\log n}))\), as shown in \cite[Theorem~1]{Mat}.
Theorem~\ref{thm:main} makes the coefficient of \(n\) in the lower bound
arbitrarily large. The argument gives no explicit rate of divergence.
The stronger conjecture \(b(n)=\Omega(n\log n)\), attributed to Pinchasi
in \cite[Section~2]{PW}, lies beyond this estimate.

A finite set is in \emph{strictly convex position} if every point
is a vertex of its convex hull. In this case Matou\v{s}ek
\cite[Theorem~3]{Mat} gives a lower bound of order \(n\log n\).
We include the weighting argument below to make clear why a large
subset in this position suffices.

\subsection{The inverse theorem and the deduction of the main result}

\begin{definition}
A \emph{tripartite family} consists of three disjoint finite vertex sets
\(A,B,Z\) and a set of edges \(F\subseteq A\times B\times Z\).
The first two parts are red and the last is blue. The degree of a vertex
is the number of edges containing it. A vertex of degree zero is isolated.
The two vertices of an edge in \(A\cup B\) are its \emph{red endpoints}.
We say that the family has \emph{pair uniqueness} if every pair of
vertices belongs to at most one edge.

In a \emph{realisation}, the vertices are distinct points of the real
projective plane \(\PP^2(\RR)\). Here \(\PP^2(\RR)\) consists of the
one-dimensional subspaces of \(\RR^3\), and a projective line consists
of those lying in a fixed two-dimensional subspace. The three vertices
of every edge must be collinear, and distinct edges must have distinct
supporting lines. This implies pair uniqueness. Extra collinearities
are allowed. A realisation is \emph{admissible} if \(A\cup B\) is in
general position.
\end{definition}

A real projective plane curve of degree \(k\) is given by a nonzero
real homogeneous polynomial of degree \(k\) in three coordinates.
We call it \emph{geometrically irreducible} if that polynomial is
irreducible over the complex field \(\mathbb C\). Conics and cubics have degrees two and
three, respectively.

\begin{theorem}[Inverse theorem for the red endpoints]\label{thm:inverse}
For every \(0<d\le1\) there are a constant \(\eta(d)>0\) and an integer
\(N_0(d)\) with the following property. Let \(N\ge N_0(d)\) be an integer.
Let \(F\) be a tripartite family with at most \(N\) vertices in each
part and \(|F|\ge dN^2\).
In every admissible realisation there is a geometrically irreducible
real conic or cubic containing both red endpoints of at least
\(\eta(d)N^2\) edges.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:inverse}]
Suppose that for some fixed \(C>0\) and arbitrarily large \(n\),
a general-position set \(P\) of size \(n\) is blocked by a set \(Q\)
of size at most \(Cn\).
Partition \(P=A\sqcup B\) as evenly as possible and put \(Z=Q\).
For each \(a\in A\), \(b\in B\), choose one \(z\in Q\cap(a,b)\)
and select the edge \((a,b,z)\).
The supporting lines are distinct by general position.
With
\[
           N=\max\{n,|Q|\},\qquad d=\frac1{5\max\{1,C\}^2},
\]
we have \(\lfloor n^2/4\rfloor\ge dN^2\) for \(n\ge3\).
Theorem~\ref{thm:inverse} gives a curve containing \(\gg_C n\) red points.
Indeed, if it contains \(r\) red points, then
\(\binom r2\ge\eta(d)N^2\) by pair uniqueness.

Two observations now suffice.
\begin{enumerate}
\item Among these red points, some \(s\gg_C n\) are in strictly convex position.
\item Any blocking set for \(s\) points in strictly convex position has size at least
\(\displaystyle s\sum_{j=1}^{\lfloor(s-1)/2\rfloor}1/j\).
\end{enumerate}
Indeed, \(Q\) blocks \emph{all} pairs in the subset from the first
observation, including pairs internal to either red part.
The second gives \(|Q|\gg_C n\log n\), contradicting the fixed budget.
The lower bound on \(s/n\) here depends on the assumed \(C\).

\step{Proof of the first observation}
Let \(f(x,y)=0\) be the equation in the original affine chart.
The polynomial \(f\) is irreducible over \(\mathbb C\), since a
factorisation would homogenise. It depends on \(y\), since a univariate
polynomial of degree at least two splits over \(\mathbb C\).
Write subscripts for partial derivatives. Exclude every real \(x\)
at which the leading coefficient in \(y\) vanishes or \(f(x,\cdot)\)
has a repeated complex root. Such a root satisfies \(f=f_y=0\).
The derivative \(f_y\) is nonzero and of smaller degree than \(f\).
By B\'ezout's theorem \cite[Section~5.3]{Ful}, two plane curves of
degrees \(k,l\) with no common component meet in at most \(kl\) points.
Thus there are only boundedly many cuts. No vertical
line is a component, so each cut removes at most three points.
On each remaining interval the ordered real roots give smooth graphs.
Simple roots continue locally by the implicit function theorem and cannot
escape to infinity on a compact subinterval where the leading coefficient
stays away from zero. On such a graph,
\[
             y''=-\frac{f_{xx}f_y^2-2f_{xy}f_xf_y+f_{yy}f_x^2}{f_y^3}.
\]
If this numerator vanished identically along a graph, then \(y''=0\)
there. The restriction of \(f\) to the resulting straight line would
be a one-variable polynomial with infinitely many zeros. The equation
of that line would divide \(f\), contrary to irreducibility.
Cutting at its zeros therefore costs only a bounded number of further
points and graphs, again by B\'ezout's theorem.
Each remaining graph is strictly convex or strictly concave.
Its tangent at any point strictly separates that point from the other
points on the graph. After discarding only \(O(1)\) red points, one
of the boundedly many graphs still contains \(\gg_C n\) of them.

\step{Proof of the second observation}
We use the weighting from \cite[proof of Theorem~3]{Mat}.
Give a chord weight \(1/j\) when its shorter boundary path has \(j\)
sides, breaking a tie arbitrarily. Suppose a blocker lies in \(k\)
open chords. These chords have disjoint endpoint sets, since two
through a common endpoint could share an interior point only if three
vertices were collinear. The endpoints of two crossing chords alternate
in the cyclic order, since the line of one chord separates the two
open boundary arcs. Thus each of the other \(k-1\) chords uses a
different vertex on the shorter open arc of the chosen chord.
It follows that \(j-1\ge k-1\) and the \(k\) weights sum to at most one.
There are \(s\) chords of each length \(1\le j<s/2\).
Summing just these lengths and charging each chord to one blocker
proves the stated bound. The harmonic sum is at least
\(\log(1+\lfloor(s-1)/2\rfloor)\) by integration.
\end{proof}

\section{Grids and the structure of the proof}

The next definition modifies the construction in \cite[Section~2]{Sar}.
We keep just the red vertices when merging grids. The resulting number
depends only on which triples occur and on the two red parts.
It is unchanged by any simultaneous permutation of the three lists
and their colours.

\begin{definition}[Grids and their unions]
A grid in \(F\) consists of three lists indexed by integers
\[
        (a_i)_{i=-6}^6,\qquad(b_j)_{j=-6}^6,\qquad(c_l)_{l=-6}^6
\]
of distinct vertices in \(A,B,Z\), respectively, with
\((a_i,b_j,c_l)\in F\) whenever \(i+j+l=0\).
Start with the sets of the \(26\) red vertices of individual grids.
Close this collection under unions of two sets with at least ten common
vertices, and denote the inclusion-maximal sets in the closure by
\(\members(F)\). For a red subset \(D\) put
\[
 F[D]=\{(a,b,z)\in F:a,b\in D\},\qquad
 \mass(F)=\max_{D\in\members(F)}|F[D]|,
\]
where the maximum of an empty collection is taken to be zero.
\end{definition}

Here and below a subfamily uses a subset of the edges and may keep
isolated vertices. They have no effect on the grids. We also write
\(F\) for its edge set. When the parts are reordered, the entries of
every edge are reordered with them and the colours travel with the parts.

Two different members of \(\members(F)\) have at most nine common vertices.
For \(E\subseteq F\), every sequence of unions in \(E\) remains valid in
\(F\), so each member of \(\members(E)\) lies in a member of \(\members(F)\).
In particular,
\begin{equation}\label{eq:mon}
                            \mass(E)\le\mass(F).
\end{equation}
No realisation is needed for these statements.

\begin{lemma}\label{lem:cubic}
In any admissible realisation, every \(D\in\members(F)\) lies on a
geometrically irreducible real conic or cubic.
\end{lemma}

\begin{proof}
Distinct curves of the indicated kind meet in at most nine points by
B\'ezout's theorem. Thus any two curves obtained for sets about to be
merged must coincide. Induction on the unions reduces the proof to a
single grid. We first find a cubic through it, then examine its factors.

\step{Propagation through nine points}
Following the propagation step of \cite[proof of Lemma~2.1]{Sar}, for \(i+j+l=0\) and
\(\max\{|i|,|j|,|l|\}<6\) use the array
\[
 \begin{pmatrix}
 a_{i-1}&b_j&c_{l+1}\\
 c_l&a_{i+1}&b_{j-1}\\
 b_{j+1}&c_{l-1}&a_i
 \end{pmatrix}.
\]
Its rows and columns are six different edges. The row lines and column
lines have nine distinct intersections, namely the nine entries.
By Chasles' theorem in the form of \cite[Proposition~4.1]{GT},
a cubic through eight
of these points contains the ninth.
Ternary cubics form a vector space of dimension ten. Vanishing at
eight points of the central array and at \(a_2\) imposes at most
nine homogeneous linear conditions, so a nonzero real solution exists.
Complete the central array, then use the centres
\[
 (1,-1,0),\quad(1,0,-1),\quad(0,1,-1),\quad(0,-1,1),\quad(-1,1,0)
\]
to add \(b_{-2},c_{-2},b_2,c_2,a_{-2}\), respectively.
For \(3\le k\le6\), the centre \((k-1,-1,2-k)\) adds \(a_k\),
since every other index has modulus at most \(k-1\).
Permuting the three parts and reversing all signs supplies the rest
of the layer.

\step{Reducible cubics}
A complex line contains at most two red points, since a line through
two real points is defined over the reals.
Three lines can therefore account for at most six red points.
The only reducible possibility is a line and an irreducible conic.
Their different degrees make both components invariant under conjugation,
so each has a real equation.
Each grid vertex lies in at least seven grid edges. Indeed an index \(i\)
leaves \(13-|i|\) choices for the second index. For a given blue vertex
at most two of those edges use a red vertex on the line component, by
pair uniqueness. Take another edge. Its two red points already account
for both possible intersections of its support with the conic.
The blue point therefore lies on the line component.
A red vertex on that line would force two of its incident edges to have
the same support. All red vertices consequently lie on the conic.
\end{proof}

\subsection{Two estimates that cannot hold together}

By Lemma~\ref{lem:cubic}, it suffices to prove \(\mass(F)\gg_d N^2\)
for admissible realisations. The contrary hypothesis will be written as
\begin{equation}\label{eq:bad}
       N\to\infty,\qquad |F|\ge dN^2,\qquad \mass(F)=o(N^2).
\end{equation}
Here \(d>0\) is fixed, each part has size at most \(N\), and the family
varies along a sequence. We suppress the sequence index.
The hypothesis persists with a possibly smaller \(d\) after keeping
a fixed positive fraction of the edges and deleting isolated vertices.
The product of any two part sizes is at least the number of edges.

\begin{proposition}[Two auxiliary representations]\label{prop:finite}
Fix \(0<d\le1\). Let \(E\) be a tripartite family with pair uniqueness,
at most \(N\) vertices per part and at least \(dN^2\) edges, where
\(N\) is a positive integer. Either of the following hypotheses implies
\(\mass(E)\gg N^2\) for all sufficiently large \(N\).
\begin{enumerate}
\item[\textup{(a)}] Fix an integer \(B_0\ge1\). In some ordering \(X,Y,W\) of the parts, vertices
\(i\in X\) and \(k\in W\) have real labels \(p_i,q_k\), respectively.
Each \(j\in Y\) carries a strictly decreasing affine function
\(f_j:\RR\to\RR\). Each label or function occurs at most \(B_0\) times
in its part, and \(q_k=f_j(p_i)\) on every edge \((i,j,k)\).
\item[\textup{(b)}] Fix a number field \(K\subset\RR\), that is, a finite
extension of the rational field \(\QQ\). A finite place \(\nu\) means a nonzero prime
ideal in the ring of algebraic integers of \(K\). For \(u\in K^\times
=K\setminus\{0\}\), let \(\ord_\nu(u)\) be the exponent of this prime
in the principal fractional ideal generated by \(u\)
\cite[Chapter~3]{Mil}. For a fixed finite set \(\Sigma\) of finite
places, a \(\Sigma\)-unit is such a \(u\) with \(\ord_\nu(u)=0\)
for every finite \(\nu\notin\Sigma\).
Each vertex \(i\) is represented by a nonzero vector \(v_i\) in one
finite-dimensional \(K\)-vector space. The one-dimensional spans are
distinct. Different edges determine distinct
projective lines, and every edge \(e\) has a relation
\begin{equation}\label{eq:unit}
                  \sum_{i\in e}\alpha_{ei}v_i=0
          \qquad\text{with all \(\alpha_{ei}\) \(\Sigma\)-units.}
\end{equation}
\end{enumerate}
The constants and thresholds depend only on \(d,B_0\) in \textup{(a)}
and on \(d,K,\Sigma\) in \textup{(b)}. Neither representation requires
general position of the red vertices.
\end{proposition}

\begin{proposition}[Extraction of local families]\label{prop:extract}
If \eqref{eq:bad} holds for admissible realisations, there is a sequence
\(R\to\infty\) and tripartite families \(E_R\) with pair uniqueness such that
\begin{equation}\label{eq:extract}
    |\operatorname{vert}(E_R)|=O(R),\qquad |E_R|\gg R^2,\qquad \mass(E_R)=o(R^2),
\end{equation}
where \(\operatorname{vert}(E_R)\) is the set of vertices incident to these edges.
Here \(R\) runs through positive integers.
Either all these families have representation \textup{(a)} of
Proposition~\ref{prop:finite} with \(B_0=1\), or they all have
representation \textup{(b)} with the same \(K\) and \(\Sigma\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
If the theorem fails, fix a witnessing \(d\), let the proposed coefficient
\(\eta\) tend to zero and take successively larger examples.
Lemma~\ref{lem:cubic} gives \eqref{eq:bad}.
Apply Proposition~\ref{prop:extract} and choose a constant \(L_0\ge1\)
so that \(|\operatorname{vert}(E_R)|\le L_0R\) throughout the sequence.
At scale \(\lceil L_0R\rceil\) the densities have a common positive lower
bound. In both cases Proposition~\ref{prop:finite} gives
\(\mass(E_R)\gg R^2\), contradicting \eqref{eq:extract}.
\end{proof}

Section~\ref{sec:labels} proves Proposition~\ref{prop:finite}.
For Proposition~\ref{prop:extract} we first control how often a single
member of \(\members(F)\) can contribute many edges to a small region.
Sections~\ref{sec:collapse}--\ref{sec:sep} provide the finite geometric
estimates. Section~\ref{sec:join} combines the resulting upper bound with
the stationary representation argument of Section~\ref{sec:rigid}.

\section{From auxiliary labels to grids}\label{sec:labels}

In this section \(E\) is tripartite with pair uniqueness and each
part has at most \(N\) vertices, for a positive integer \(N\).
In density bounds \(0<d\le1\) is fixed. We may permute the parts when working with labels.
The original two red parts always determine \(\members(E)\).

\subsection{Additive labels and affine functions}

\begin{lemma}[Additive labels]\label{lem:add}
Fix an integer \(B_0\ge1\) and suppose \(|E|\ge dN^2\).
Assign a real number to each vertex,
using any one value at most \(B_0\) times per part. If the three labels on each edge sum
to zero, then \(\mass(E)\gg_{d,B_0}N^2\) for sufficiently large \(N\).
\end{lemma}

\begin{proof}
We adapt \cite[Proposition~4.1]{Sar} by putting the two red parts first.
Independently retain one uniformly chosen representative of each label
in each part. An edge survives with probability at least \(B_0^{-3}\),
so some choice retains positive density.
In the Cartesian product of the two remaining red label sets, mark
the pairs coming from surviving edges.
Their sums take at most \(N\) values.

We claim that for one common \(t\in\RR\setminus\{0\}\) there are
\(\gg_{d,B_0}N^2\) distinct centres \((u,v)\) such that
\[
              (u+it,v+jt)\text{ is marked for all }-6\le i,j\le6 .
\]
Each centre gives a grid with lists labelled \(u+it,v+jt,-u-v+lt\).
Every required blue label is supplied by a marked pair, and injectivity
ensures that all pairs requiring this label use the same vertex.
Indeed for the third index \(l\) one can take \(i=-l\) and \(j=0\).
View the centres as edges of a bipartite graph on the red label sets.
Two centres sharing an endpoint share the entire list of thirteen
vertices at that endpoint, since their step is the same. Thus all grids in a
connected component can be merged.
If component \(j\) has \(e_j^*\) edges and part sizes \(r_j,s_j\), then
\[
 \sum_j\sqrt{e_j^*}\le\sum_j\sqrt{r_js_j}
 \le\sqrt{\Big(\sum_jr_j\Big)\Big(\sum_js_j\Big)}\le N .
\]
Since \(\sum_j e_j^*\le N\sqrt{\max_j e_j^*}\), one component has
\(\gg_{d,B_0}N^2\) edges. Its distinct central triples are counted
by one member of \(\members(E)\).

\step{Proof of the claim}
We use the integer model constructed in \cite[proof of
Proposition~4.1, up to the partition into small squares]{Sar}.
The precise intermediate result we need is as follows. Given two
real sets of size at most \(N\), at least a fixed positive multiple
of \(N^2\) marked pairs and at most \(N\) sums on those pairs, one
can restrict the sets while keeping a positive multiple of \(N^2\)
marks and map their union injectively to the integers in \([0,m)\)
for some \(m=O(N)\). Equal differences of images must come from
equal differences of the original numbers. The constants depend only
on the original density.

All three inputs were verified above. This step in the cited proof
uses walks of three marked pairs to bound the size of a restricted
sumset. A doubling estimate then bounds the number of differences
of two sums, and rounding after a common dilation separates every
nonzero such difference from zero. It uses only the two label sets
and their marked pairs. In particular it precedes any choice of
which vertices are used to join two grids.

The marked pairs now occupy a positive fraction of the integer square
\([0,m)^2\cap\ZZ^2\), where \(\ZZ\) denotes the integers. Partition it into squares of fixed large side,
losing only a boundary strip. A positive fraction of the smaller squares
have density bounded below. Choose the side large enough for the finite
multidimensional Szemer\'edi theorem \cite[Theorem~B]{FK} to give
a translated positive integer dilate of \(\{-6,\ldots,6\}^2\) in each.
Only boundedly many integer steps are possible. Since the marked pairs
require \(m\asymp_{d,B_0}N\), one step occurs at
\(\gg_{d,B_0}N^2\) distinct centres. Every adjacent difference along
either axis lifts to the same nonzero real step, proving the claim.

For completeness, the finite version just used follows from the positive
upper density version in \cite[Theorem~B]{FK}. Otherwise translate
counterexamples of increasing side \(s\) into \([s,2s)^2\), with each
side more than four times its predecessor. Their union has positive
upper density. A grid in the union must lie in a single square. Indeed,
if its first coordinates meet two of the intervals and the last one
met starts at \(s\), one adjacent gap exceeds \(s/2\). Twelve equal
gaps cannot then fit below \(2s\). All first coordinates thus belong
to one interval, which identifies the square.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite}\textup{(a)}]
We use the reduction in \cite[Lemma~4.2]{Sar}. Choose one vertex per
value or function as in Lemma~\ref{lem:add}, retaining
\(\gg_{d,B_0}N^2\) edges.
Let \(U_0\) be the union of the two outer label sets.
Every middle vertex is incident to at most \(N\) edges.
Discarding the ones of degree below half the retained edge count
divided by \(N\) leaves \(\gg_{d,B_0}N\) vertices.
Their graphs are distinct nonhorizontal, nonvertical lines, each
meeting \(U_0\times U_0\) in \(\gg_{d,B_0}N\) distinct points,
by pair uniqueness. Thus \(|U_0|\asymp_{d,B_0}N\).
In the real case of \cite[Theorem~2.3]{PRRW} both the number of lines
and the side size are of order \(N\), and the required fraction of a
side on each line is bounded below by a positive constant.
The theorem gives \(\gg_{d,B_0}N\) parallel or concurrent lines.
Keep their edges and omit isolated vertices.

In the parallel case write \(q_k=\sigma p_i+\tau_j\) with \(\sigma<0\).
Use the additive labels \(\sigma p_i,\tau_j,-q_k\).
In the concurrent case, with common point \((p_*,q_*)\), discard the
at most one edge using that pair, by pair uniqueness. Any edge using
either of the two values must use both, because every slope is nonzero.
Omit newly isolated vertices. For each remaining edge,
\[
        \log|p_i-p_*|+\log|f'_j|-\log|q_k-q_*|=0 .
\]
The slopes are distinct and negative, so all label multiplicities are at
most two. Apply Lemma~\ref{lem:add} in the original colour order.
\end{proof}

\subsection{Gluing cells along one red part}

We replace \cite[Lemma~5.2]{Sar} by an argument that counts overlaps
in one red part. Use the notation of Proposition~\ref{prop:finite}\textup{(a)},
now allowing arbitrary multiplicities. For each pair of outer values \(p,q\)
form a \emph{cell} with parts
\[
 X_p=\{i:p_i=p\},\qquad Y_{pq}=\{j:f_j(p)=q\},\qquad W_q=\{k:q_k=q\}.
\]
Write \(E_{pq}=E\cap(X_p\times Y_{pq}\times W_q)\), and let \(M_{pq}\)
be the largest of the three fibre sizes.
For example, a middle vertex belongs to every cell for which its
function sends the first outer value to the second. These middle fibres
can overlap, but each edge is in just one cell. For zero-sum labels with middle value \(u_j\) the same notation
applies with \(f_j(p)=-p-u_j\).

\begin{lemma}\label{lem:glue}
Suppose a collection of cells accounts for at least \(\delta N^2\) edges,
where \(\delta>0\). Suppose also that throughout this collection
\begin{equation}\label{eq:cell}
               \mass(E_{pq})\ge\beta M_{pq}^2
                         \quad\text{whenever }M_{pq}\ge M_0,
\end{equation}
for fixed \(\beta>0\) and an integer \(M_0\ge1\).
Then \(\mass(E)\gg_{\delta,\beta,M_0}N^2\) for sufficiently large \(N\).
\end{lemma}

\begin{proof}
We may assume \(\beta\le1\) and increase \(M_0\) in terms of \(\beta\).
If cells below the threshold carry at least \(\delta N^2/2\) edges,
their union after deletion of isolated vertices has multiplicities
below \(M_0\). Indeed, a cell using a function includes all its copies
in the middle fibre. Apply Proposition~\ref{prop:finite}\textup{(a)}
and \eqref{eq:mon}.

Otherwise choose at least \(\beta M_{pq}^2\) edges in each large cell as
in \eqref{eq:cell}. Assign them to a single \(D\in\members(E)\)
containing their red endpoints, using the inclusion preceding \eqref{eq:mon}.
Each cell has at most \(M_{pq}^2\) edges by pair uniqueness.
Thus at least \(c_0N^2\) edges have been assigned, where \(c_0=\beta\delta/2\).

At least one outer part is red. Inverting all the functions and exchanging
the outer parts if necessary, assume that \(X\) is red.
Denote the other red part by \(X'\), which may be \(Y\).
Write \(s_p=|X_p|\).
A vertex participates in at most \(M_{pq}\) edges of a cell. Hence
\[
     |D\cap X_p|\ge\beta M_{pq}\ge\beta s_p,\qquad s_p\ge\beta M_0
\]
whenever the cell is assigned to \(D\).
Put \(J_0=\lfloor2/\beta\rfloor+1\).
If cells with the same \(p\) were assigned to \(J_0\) different members, their union inside
\(X_p\) would have size at least \(J_0\beta s_p-9\binom{J_0}2>s_p\)
for our sufficiently large threshold \(M_0\). Consequently
\[
              \sum_{(p,D)\ \text{used in an assignment}}s_p\le J_0N .
\]
For fixed \((p,D)\), the total number assigned over all \(q\) is at most
\(s_p|X'\cap D|\), since the two red endpoints determine the edge.
Put \(\tau=c_0/(2J_0)\). Members with \(|X'\cap D|<\tau N\) receive at
most \(c_0N^2/2\) edges in total.
There are at most \(\binom N{10}/\binom{\lceil\tau N\rceil}{10}=O_\tau(1)\)
remaining members, as each ten-element subset belongs to at most one.
One of them receives a positive proportion of the edges.
\end{proof}

Here and in Section~\ref{sec:collapse} we use the density from
\cite[Section~5]{Sar}. For a family \(E\) with specified parts of
positive sizes \(r_1,r_2,r_3\), including their isolated vertices, put
\[
 \omega(E)=(r_1r_2r_3)^{2/3},\qquad
 \rho(E)=|E|/\omega(E),\qquad M(E)=\max_i r_i.
\]
In a cell include every vertex of each fibre, and omit cells with an
empty fibre. Pair uniqueness gives
\begin{equation}\label{eq:density}
              \rho(E)\le1,\qquad \min_i r_i\ge\rho(E)^3 M(E).
\end{equation}
Indeed, if the sizes in increasing order are \(r\le s\le t\), then
\(|E|\le rs\) and \(\rho(E)^3\le rs/t^2\le r/t\).

\begin{lemma}[Cell weights]\label{lem:weights}
We have \(\sum_{p,q}\omega(E_{pq})\le\omega(E)\).
For each \(\epsilon>0\) the right side can be replaced by
\((1-\gamma)\omega(E)\) for some \(\gamma=\gamma(\epsilon)>0\),
unless a single cell contains at least a \(1-\epsilon\) fraction
of every part.
\end{lemma}

\begin{proof}
Let \(P_p=|X_p|/|X|\), \(Q_q=|W_q|/|W|\) and \(T_{pq}=|Y_{pq}|/|Y|\).
The last is the probability that \(f_j(p)=q\) for a uniform \(j\in Y\).
The ratio of the weight sum to \(\omega(E)\) is
\(\sum_{p,q}(P_pQ_qT_{pq})^{2/3}\).
The arrays \(P_pQ_q,P_pT_{pq},Q_qT_{pq}\) each have sum at most one
by injectivity of the functions. The arithmetic-geometric mean inequality
proves the first bound. The stability assertion is \cite[Lemma~5.1]{Sar},
which applies to strictly decreasing functions of arbitrary multiplicities.
\end{proof}

In particular, when \(|E|\ge dN^2\), cells with \(\rho(E_{pq})<d/2\)
carry at most \(d\omega(E)/2\le dN^2/2\) edges.
Every remaining cell satisfies \(|E_{pq}|\gg_d M_{pq}^2\) by
\eqref{eq:density}. To apply Lemma~\ref{lem:glue} it thus suffices
to handle large cells of fixed positive density.

\subsection{Coefficients over a fixed number field}

We record one external estimate used also in Section~\ref{sec:collapse}.
Over a field with an absolute value, take distinct affine points with
first coordinates \(x_i\), in three parts of size at most \(N\).
Suppose that at least \(dN^2\) triples lie on distinct lines and satisfy
\begin{equation}\label{eq:gap}
                  0<|x_i|\le |x_j|/100,\qquad |x_j|\le |x_k|/100
\end{equation}
with first, middle and last vertices \(i,j,k\), respectively.
By \cite[Lemma~5.4]{Sar}, for sufficiently large \(N\) there are real
labels \(\xi_i,\zeta_k\) on the outer parts with
\begin{equation}\label{eq:log}
                 \xi_i-\log|x_j|-\zeta_k=O(1)
\end{equation}
on \(\gg_d N^2\) edges, with an absolute error bound.
The lemma compares slopes of distinct supports through a middle vertex.
It imposes no bound on the number of other points on a line.
Its use here is independent of the colouring.

\begin{proof}[Proof of Proposition~\ref{prop:finite}\textup{(b)}]
We use the place-by-place reduction of \cite[proof of Theorem~6.1,
equations (6.1)--(6.2)]{Sar}. The aim is to reduce the coefficient
ratios to a fixed finite set and then invoke Lemma~\ref{lem:add}.
Let \(\mathcal V\) consist of \(\Sigma\) and the archimedean places,
that is, the embeddings into \(\mathbb C\) up to conjugation.
At these embeddings use the usual modulus. At a finite place use
\(|u|_\nu=2^{-\ord_\nu(u)}\) for \(u\ne0\), and \(|0|_\nu=0\).
This is an absolute value by the valuation inequality
\cite[Chapter~3]{Mil}. For \(\gamma\in K^\times\), write
\(\Lambda(\gamma)=(\log|\gamma|_\nu)_{\nu\in\mathcal V}\).

\step{The single-place claim}
For each \(\nu\in\mathcal V\) the claim at \cite[equation~(6.2)
and its proof]{Sar} allows us to retain a positive fraction of the edges
and assign real labels summing to zero on them.
Within each resulting cell there are numbers \(h_{i,\nu}\) such that
the three quantities
\begin{equation}\label{eq:place}
                  \log|\alpha_{ei}|_\nu-h_{i,\nu}\qquad(i\in e)
\end{equation}
differ pairwise by \(O(1)\) on every edge, uniformly over the cells.
Here is why this step applies. Its input is a dense family represented
by distinct points and distinct edge lines over \(K\), with nonzero
coefficients in the edge relations. These are precisely our assumptions.
The proof there starts by passing to three parts. We already have these.
After omitting isolated vertices the total size lies between
\(\sqrt d\,N\) and \(3N\), by pair uniqueness, so the change from
a total size bound to a bound per part changes only the density constant.
A generic linear map to \(K^3\) preserves distinct points and edge lines
and gives distinct affine abscissas. The excluded rank drops and zero
denominators are finitely many proper polynomial conditions over the
infinite field \(K\). Writing the projected vectors as
\(\kappa_i(1,x_i,y_i)\), the relation on \((i,j,k)\) gives
\[
 (\alpha_{ei}\kappa_i,\alpha_{ej}\kappa_j,\alpha_{ek}\kappa_k)
 \ \text{proportional to}\ (x_j-x_k,x_k-x_i,x_i-x_j).
\]
Indeed, both rows are orthogonal to \((1,1,1)\) and \((x_i,x_j,x_k)\).
Sarkar's argument compares the three distances at \(\nu\) and uses
\eqref{eq:gap}--\eqref{eq:log} when their scales separate. The claim
precedes the grid-counting step of that proof and uses no bound on
other collinearities.

Apply it successively to the retained edges at the finitely many
places. This leaves \(\gg_{d,K,\Sigma}N^2\) edges.
The label of each vertex is now a vector indexed by the places.
A linear functional outside finitely many hyperplanes separates the
distinct vectors within each part and preserves the zero sums.
On zero-sum edges the two outer labels determine the middle label.
The new cells thus fix the label in each of the three parts at every
place, even if the parts were permuted differently at different places.
The numbers in \eqref{eq:place} can be used separately within each
new cell.

\step{Deduction from the claim}
By Lemmas~\ref{lem:weights} and~\ref{lem:glue} we need only establish
\eqref{eq:cell} in large new cells of fixed positive density.
In one such cell let \(H_i^*=(h_{i,\nu})_{\nu\in\mathcal V}\), and let
\(\Gamma\) be the multiplicative group of \(\Sigma\)-units.
For any two vertices of one edge we have
\[
             \Lambda(\alpha_{ei}/\alpha_{ej})
                    =H_i^*-H_j^*+O_{K,\Sigma}(1).
\]
Take a basis of the real span of \(\Lambda(\Gamma)\) consisting of
images of units. For each \(H_i^*\), express its orthogonal projection
in that basis. Rounding the coefficients changes the projection by a
bounded amount, depending only on the basis. The rounded vector is an
integer combination of images of units, hence equals \(\Lambda(\gamma_i)\)
for some \(\gamma_i\in\Gamma\). Since the left side already lies in this span,
replacing each \(H_i^*\) by the rounded projection preserves the estimate.
After replacing \(v_i\) by \(\gamma_i v_i\), all ratios of the new
coefficients \(\alpha_{ei}/\gamma_i\) are units with bounded \(\Lambda\).

Only finitely many such units exist. Indeed their valuations at \(\Sigma\)
are bounded below and all other finite valuations vanish. A sufficiently
large power of the product of the rational primes below \(\Sigma\)
therefore makes each unit integral by ideal factorisation
\cite[Chapters~2--3]{Mil}. The archimedean estimates bound every conjugate
of the resulting algebraic integers. Their monic minimal polynomials
have integral coefficients
and degree at most \([K:\QQ]\), the dimension of \(K\) over \(\QQ\), so the elementary symmetric functions
of the conjugates admit only finitely many values.
Divide the three coefficients of each edge by the first, retain the most
frequent triple and absorb its entries into the vectors in the three
parts. This leaves \(\gg_{d,K,\Sigma}M_{pq}^2\) edges on which the vectors
sum to zero. A generic real linear functional separates each finite set
of distinct representatives, giving injective additive labels.
Lemma~\ref{lem:add} proves \eqref{eq:cell}.
\end{proof}

\section{Collapsing intervals in a fixed family}\label{sec:collapse}

Here \(X,Y,W\) are any fixed ordering of the three coloured parts.
The first and third parts are called outer and the second one middle. There are
two distinct limits in this section. For each individual finite family
we may vary the affine realisation along a sequence. The conclusions
are uniform in that sequence. Only then may the size of the family grow.

\begin{lemma}[Collapse of the outer parts]\label{lem:collapse}
Fix \(0<d\le1\) and a positive integer \(N\).
Consider a fixed tripartite family \(E\) with at most \(N\) vertices
per part and \(|E|\ge dN^2\). Suppose it has a sequence of admissible realisations
in which the abscissas of the outer parts \(X,W\) tend to \(0,1\),
respectively, and each abscissa in the middle part \(Y\) tends to a
point of \((0,1)\). Then \(\mass(E)\gg_d N^2\) for all sufficiently
large \(N\), with threshold depending only on \(d\).
\end{lemma}

\begin{proof}
We follow the density increment of \cite[Proposition~5.3]{Sar}.
The limiting ordinates will give a nontrivial partition into cells.
The strict inequality in Lemma~\ref{lem:weights} forces a density increase
in a collection of cells to which Lemma~\ref{lem:glue} applies.

\step{Maximising a limiting density}
Suppose the conclusion fails. Among sequences of families admitting the
stated collapse, with \(M(E)\to\infty\) and \(\mass(E)=o(M(E)^2)\),
let \(\rho_*\) be the supremum of all attainable limits of \(\rho(E)\).
In the initial counterexamples \(M(E)\asymp_d N\) by pair uniqueness,
so \(0<\rho_*\le1\). For each integer \(j\ge1\) take a sequence with
limit within \(1/j\) of the supremum, then an example from it with
\(M(E)\ge j\), \(\mass(E)/M(E)^2\le1/j\), and density within \(1/j\)
of that limit. This gives one sequence attaining \(\rho_*\).

In each family take nonempty subsets of the three parts maximising
\(|E|/(r_1r_2r_3)^{1/3}\), computed using all edges between the subsets.
If the old and new products of sizes are \(v\) and \(v'\), respectively,
then \((v')^{1/3}\ge\rho(E)v^{1/3}\) by maximality and \eqref{eq:density}.
Indeed the old objective is \(\rho(E)v^{1/3}\) and the new one is
at most \((v')^{1/3}\). By \eqref{eq:density} the old sizes are comparable,
so the new scale is comparable to the old one. As \(v'\le v\), the
density cannot decrease.
It must still tend to \(\rho_*\) by the supremum property and
\eqref{eq:mon}. Continue to write \(E\) for the new family and put \(M=M(E)\).
Deleting one vertex from part \(a\) and comparing shows that its degree
is at least
\[
     |E|\bigl(1-(1-1/r_a)^{1/3}\bigr)\ \ge\ |E|/(3M)\ \gg_{\rho_*} M .
\]

\step{Obtaining the cells}
Fix one sufficiently large family in this sequence. Choose one vertex
from each outer part. In its sequence of realisations, subtract the affine
function through the two chosen points from all ordinates and divide by
the largest absolute outer ordinate after subtraction.
At least one outer part is red and has at least three vertices.
General position of this part ensures a nonzero divisor.
Take a subsequence giving limiting outer ordinates \(p_i,q_k\).
Each part has a zero value and at least one also has a value of modulus one.
Every middle vertex has an incident edge, so interpolation gives a finite
limiting ordinate \(t_j\). If \(s_j\in(0,1)\) is its limiting abscissa,
then on every incident edge
\[
                  q_k=f_j(p_i)=\frac{t_j-(1-s_j)p_i}{s_j}.
\]
These functions are strictly decreasing.

No cell contains a \(1-\epsilon\) fraction of each part, for a sufficiently
small \(\epsilon>0\) depending only on \(\rho_*\).
Indeed one outer part splits, so some vertex is outside the proposed
cell. If two vertices of an edge belong to their respective fibres
of the cell, so does the third. This follows from the defining affine
equation, using invertibility when solving for the first label.
Each edge through the outside vertex must therefore use another outside
vertex. Its degree is at most \(2\epsilon M\) by pair uniqueness,
contradicting the degree bound.

\step{The increment}
The cell weights sum to at most \((1-\gamma)\omega(E)\) for a fixed
\(\gamma>0\) by Lemma~\ref{lem:weights}.
Choose \(\sigma>0\) with \((\rho_*+\sigma)(1-\gamma)<\rho_*\).
The total number of edges contributed by cells below density
\(\rho_*+\sigma\) is at most \((\rho_*+\sigma)(1-\gamma)\omega(E)\).
Since \(\rho(E)\to\rho_*\) and \(\omega(E)\gg_{\rho_*}M^2\),
the remaining cells carry \(\gg_{\rho_*}M^2\) edges.
Each cell inherits the sequence of collapsing realisations.
All sufficiently large cells of this higher density satisfy
\eqref{eq:cell} with uniform constants. Otherwise choose such cells with
\(M_{pq}\to\infty\) and \(\mass(E_{pq})/M_{pq}^2\to0\), and pass to a
convergent subsequence of densities, contrary to the definition of \(\rho_*\).
Lemma~\ref{lem:glue} gives \(\mass(E)\gg M^2\), a contradiction.
\end{proof}

\begin{lemma}[Collapse relative to the gaps]\label{lem:relative}
The conclusion of Lemma~\ref{lem:collapse} still holds if the abscissas
in the three parts lie, respectively, in
\begin{equation}\label{eq:rel}
 [-a,0],\quad[u,v],\quad[1,1+c],\qquad
 0<u\le v<1,\quad 0\le a\le\alpha u,\quad 0\le c\le\alpha(1-v),
\end{equation}
where \(\alpha>0\) tends to zero and the endpoints can vary.
\end{lemma}

\begin{proof}
Use the projective change from \cite[Proposition~5.5]{Sar}
\[
                       w=\frac{x+2\alpha u}{1+2\alpha(1-v)-x},
\]
dividing the ordinate by the same denominator.
The new abscissas are positive. The first numerator is at most
\(2\alpha u\), whereas the middle one is at least \(u\). Similarly,
the last denominator is at most \(2\alpha(1-v)\) and the middle one
is at least \(1-v\). By monotonicity of the other factors this gives
\(w_i/w_j,w_j/w_k\le2\alpha\) on each edge.
Apply \eqref{eq:gap}--\eqref{eq:log} along the tail of the sequence.
The family is fixed and finite, so we can pass to a subsequence with
the same \(\gg_d N^2\) edges retained throughout. Delete unused vertices.

Take the quotient of the real vector space of sequences by its
subspace of bounded sequences.
By \eqref{eq:log} the classes of \(\xi_i,-\log w_j,-\zeta_k\) sum to zero
on the retained edges. Embed their finite-dimensional rational span
into \(\RR\) by mapping a basis to rationally independent reals.
This gives zero-sum labels and preserves equality of classes.
In any cell containing an edge fix a middle vertex \(j_0\) and use
the projective change \((w,y)\mapsto(w,y)/(w+w_{j_0})\), with \(y\)
the ordinate after the first change. The bounds \(w_i/w_{j_0}\le2\alpha\)
and \(w_{j_0}/w_k\le2\alpha\) hold for all vertices of the respective
outer fibres by the interval bounds. Consequently the left and right parts tend to \(0\) and \(1\),
respectively. For vertices of the middle fibre
\(\log(w_j/w_{j_0})\) is bounded, so a further subsequence has all
middle limits in \((0,1)\).
By the observation after Lemma~\ref{lem:weights}, a positive proportion
of the retained edges lie in cells of fixed positive density.
Apply Lemma~\ref{lem:collapse} in the large ones, then
Lemma~\ref{lem:glue} and \eqref{eq:mon}.
\end{proof}

\section{Local counts on red curves}

Return to an admissible realisation in affine coordinates with distinct
abscissas. A strip here is the closed region between two continuous
piecewise affine functions on an interval, with the upper function
strictly above the lower one.

\begin{proposition}[Local count]\label{prop:local}
Fix \(\theta>0\) and \(L_1\ge1\). Let \(F\) have an admissible
affine realisation with distinct abscissas and at most \(N\) vertices
per part. For a real scale \(R\ge1\), suppose that \(m\) pairwise
edge-disjoint subfamilies have
size at least \(\theta R^2\) each. Each lies in some \(F[D]\) with
\(D\in\members(F)\) and has all its red endpoints in a strip containing
at most \(L_1 R\) red points, with at most \(L_1\) affine pieces on either boundary.
The strip and \(D\) may vary with the subfamily.
For sufficiently large \(R\),
\begin{equation}\label{eq:local}
          \frac{mR^2}{N^2}\ll_{\theta,L_1}
                       \frac{\sqrt{\mass(F)}}N+\frac1R .
\end{equation}
There is no restriction on the blue points in a strip.
\end{proposition}

\begin{proof}
We adapt the short-arc estimates of \cite[Lemmas~3.1--3.3]{Sar}.
Assign to each \(D\) one curve from Lemma~\ref{lem:cubic}.
Decompose each distinct curve once into smooth graphs and boundedly many
exceptional points, cutting at leading-coefficient zeros and vertical
critical values as in the proof of Theorem~\ref{thm:main}.

We shall draw a graph using short arcs of these curves. The crossing
inequality will bound how many members can provide many such arcs.
The windows below keep the number of arcs with the same endpoints
bounded, even when several members use one curve.

Fix integers \(1\le a\le L\).
A \emph{start} of \(D\) is a point \(p\in D\) with a rightward closed
arc on one graph ending at \(q\in D\), containing \(a\) or more additional
vertices of \(D\) strictly between its endpoints. The whole arc must
fit in a window of the following kind.
The window extends from the abscissa \(x_p\) to \(x_q\) between affine
bounds, with one endpoint on the upper and the other on the lower bound.
It contains at most \(L\) red points in total.

\step{Two estimates and their use}
If \(a^2/L\) is sufficiently large and each member \(D\in\members(F)\)
has a weight \(r_D\) between zero and its number of starts, we claim that
\begin{equation}\label{eq:starts}
             \sum_{\substack{D\in\members(F)\\ w\le r_D\le H}}r_D^2
                  \ll_{a,L}NH+N^2/w\qquad(1\le w\le H).
\end{equation}
We also claim that in any one strip of the proposition all but
\begin{equation}\label{eq:lost}
                   O_{L_1}\bigl(a+1+R(a+2)/L\bigr)
\end{equation}
of the points of \(D\) in the strip are starts.

Choose \(L/a\) sufficiently large in terms of \(\theta,L_1\), then
take \(a\) large enough at this fixed ratio, and finally take \(R\)
large. We can thus make \eqref{eq:lost} at most \(\theta R/(2L_1)\).
Each exceptional point can be paired with at most \(L_1R\) other red
points of the strip, by pair uniqueness.
By \eqref{eq:lost} each subfamily retains at least \(\theta R^2/2\)
edges with both endpoints starts of the assigned member.
Pool these retained edges by member and let \(r_D^2\) be the number
assigned to \(D\). Pair uniqueness bounds \(r_D\) by its number of starts.
Each positive \(r_D\) lies between \(\sqrt{\theta/2}\,R\) and
\(\sqrt{\mass(F)}\). Applying \eqref{eq:starts} when \(m>0\) gives
\[
               m\theta R^2/2\le\sum_D r_D^2
                  \ll_{a,L,\theta}N\sqrt{\mass(F)}+N^2/R ,
\]
which gives \eqref{eq:local}. We prove the two estimates in turn.
\step{Counting starts}
Any set of at most \(4L\) red points meets at most \(O(L/a)\) members
in at least \(a\) points each. Indeed for \(j=\lfloor8L/a\rfloor+1\)
such members the union of the intersections would have size at least
\(ja-9\binom j2>4L\) when \(a^2/L\) is sufficiently large.
For fixed endpoints \(p,q\), the union of all witnessing windows contains
at most \(4L\) red points. Every window contains the chord \(pq\)
by convexity.
Above it the portions with upper line through \(p\) are nested as the
slope varies, as are those with upper line through \(q\).
There are two analogous families below the chord.
Each nested family covers at most \(L\) red points, since the red set
is finite. Thus only \(O(L/a)\) members can use the same endpoints.

Take \(t\) members with at least \(s\) starts each and one witnessing arc
for each of \(s\) chosen starts per member.
On each graph of each distinct curve consider the arcs from all members
together. Repeatedly keep the arc with earliest right endpoint and remove
all others meeting it. Every arc processed in this step contains that
endpoint and has at most \(L\) red points. All its red points are among
the nearest \(L\) red points on that graph on either side of the endpoint
and the endpoint itself. This gives a common set of at most \(2L+1\)
red points. By the preceding intersection bound the arcs come from
\(O(L/a)\)
members, with at most \(2L+1\) possible starts per member.
Thus each step processes \(O_{a,L}(1)\) arcs.

At most one arc was kept per start of each member. The bound for fixed
endpoints therefore allows us to keep just one arc per endpoint pair
and still have a simple graph on at most \(2N\) vertices with
\(e_0\gg_{a,L}ts\) edges. Arcs on one curve are disjoint and distinct
curves meet at most nine times. For a drawing in general position, use
only the endpoints of retained arcs as vertices. Put small disjoint
discs around all contacts, including endpoints on other arcs.
Inside each disc draw a radius to the vertex for every ending arc
and a chord for each passing arc. Perturb the chords slightly to avoid
the vertex and multiple crossings. This costs at most a constant per
pair of arcs incident at a contact. Each such pair uses two different
curves. The crossing number is therefore \(O(t^2)\).
By the crossing inequality \cite[Theorem~1]{Sze}, either \(e_0=O(N)\)
or \(e_0^3/N^2\ll t^2\). Consequently
\[
                      t\ll_{a,L} N/s+N^2/s^3 .
\]
For nonintegral \(s\ge1\) use \(\lceil s\rceil\) starts in this argument.
For \(j=0,1,\ldots\) group the weights in \([2^jw,2^{j+1}w)\) up to \(H\).
Multiplying the count in each group by \((2^{j+1}w)^2\) and summing
the two geometric series gives \eqref{eq:starts}.

\step{Exceptions in a strip}
On one common affine piece write the strip as
\(f(x)\le y\le f(x)+g(x)\), with \(g>0\).
On each graph consider \(u(x,y)=(y-f(x))/g(x)\).
Cut at piece endpoints, strip boundaries and critical points of \(u\).
For curve equation \(\Phi=0\) the latter satisfy
\(u_x\Phi_y-u_y\Phi_x=0\), by differentiation along the graph.
Clearing denominators gives a bounded-degree polynomial.
If it vanished along an entire graph, \(u\) would be constant there,
placing the graph in a line. Irreducibility excludes this.
B\'ezout's theorem therefore bounds the number of critical points
and of intersections with the two affine boundaries.

Order the vertices of \(D\) from left to right within each piece.
For every starting index for which this is possible, take a block of
\(a+2\) consecutive vertices and use its first and last points as endpoints.
The two endpoint levels of \(u\) give a window inside the strip
containing the intervening arc. At each abscissa at most \(a+2\)
windows per graph overlap, and at most three graphs occur there.
The sum of red point counts of the windows is at most \(3L_1R(a+2)\).
At most \(3L_1R(a+2)/L\) windows are too large.
Accounting also for cuts and list ends proves \eqref{eq:lost}.
\end{proof}

\section{Separating the three parts in projection}\label{sec:sep}
A projection can put almost all points very close together.
We find a projective change that keeps the three parts a fixed distance
apart after we restrict to a family of positive density.
The proof uses the quantile argument of \cite[Section~7]{Sar} and a
sampling argument that allows arbitrarily many concurrent blue lines.

\begin{proposition}\label{prop:sep}
Under \eqref{eq:bad}, after passing to a subsequence, retaining a positive
fraction of the edges and changing projective charts, we still have
\eqref{eq:bad} and the three parts occupy fixed closed abscissa intervals
\begin{equation}\label{eq:interval}
 I_1<I_2<I_3\subset[0,1],\qquad
               \dist(I_j,I_k)\ge\Delta>0\quad(j\ne k).
\end{equation}
Here \(I_j<I_k\) means every point of \(I_j\) precedes every point
of \(I_k\), and \(\dist\) is the minimum distance between intervals.
All abscissas are distinct. Colours retain their original meaning.
\end{proposition}

\begin{proof}
Choose an affine chart containing all the points and a projection with
distinct abscissas. For two intervals \(I=[a,b]\), \(J=[c,e]\) with
\(b<c\), set
\[
                      \chi(I,J)=\frac{(b-a)(e-c)}{(c-a)(e-b)}.
\]
Each width divided by that width plus the gap is a factor of \(\chi\).
Thus enlargement can only increase \(\chi\) while the intervals remain
disjoint. Regard the real projective line as a circle. For two disjoint
closed arcs take their endpoints in cyclic order, starting with the
first endpoint of either arc. The same formula, with differences replaced
by absolute determinants of homogeneous representatives, is independent
of the representatives. Every endpoint occurs once above and once below.
Reversing cyclic order or interchanging the arcs has no effect.
A projectivity multiplies the determinants by the same factor, proving
invariance even if the pole is in a gap.

\step{The obstruction to separation}
Suppose three disjoint intervals have all their pairwise cross ratios
tending to zero. We claim that the number of selected edges meeting
each interval once must then be \(o(N^2)\). An edge meets an interval
when the abscissa of one of its vertices belongs to it.
We first deduce the proposition from this claim.
Here the quantile argument of \cite[proof of Lemma~7.2]{Sar} applies,
since its only other incidence input is pair uniqueness.

Write \(m_0\asymp N\) for the total number of vertices.
Number the abscissas in increasing order from \(1\) to \(m_0\).
For each edge put mass \(m_0^{-2}\) at its three increasing ranks divided
by \(m_0\). Take a weakly convergent subsequence on \([0,1]^3\) with
limit \(\lambda\). The masses are bounded and bounded away from zero.
Each two-coordinate marginal is dominated by planar Lebesgue measure,
by comparing with the full rank lattice using pair uniqueness and
Riemann sums. Thus almost every triple has distinct coordinates in
\((0,1)\), and fixed box boundaries are null.
Let \(q_{m_0}(s)\) be the abscissa of rank \(\lceil m_0s\rceil\)
for \(0<s<1\). Pass diagonally to limits in \([0,\infty]\) of ratios
of positive quantile differences at rational arguments. For a closed
rational interval in rank space use the abscissa interval between
the two corresponding quantiles.
For almost every support triple there is a pair \(p<q\) of its coordinates
whose disjoint rational interval neighbourhoods always have positive
limiting cross ratio in abscissa space.
Otherwise one could choose neighbourhoods of limiting cross ratio zero
for each pair and shrink the three neighbourhoods simultaneously.
The resulting box contains the support triple in its interior, so its
mass tends to a positive number. All its edges meet the three abscissa
intervals, contradicting the claim.

Fix a rational separator \(p<t<q\).
Classify the distances \(d_{m_0}(s)=|q_{m_0}(s)-q_{m_0}(t)|\), for
rational \(s\ne t\), by equivalence under finite positive limiting ratio.
Order the classes from smaller to larger scales, so that a lower class
divided by a higher one tends to zero. Embed this countable order in
\((0,1)\) by inserting one value at a time between its previously placed
neighbours. Extend the values monotonically on each side of \(t\).
We can discard all discontinuities for all rational separators, since
there are only countably many.
For rational \(a<p<c<t<b<q<e\), positivity of the limiting cross ratio
for the neighbourhoods \([a,c],[b,e]\) makes both widths at least a fixed
positive multiple of the gap. Hence \(d_{m_0}(a)\gg d_{m_0}(b)\) and
\(d_{m_0}(e)\gg d_{m_0}(c)\). Hence the class value at \(a\) is at
least the one at \(b\), and the value at \(e\) is at least the one
at \(c\). Shrinking to the continuity points \(p,q\) gives equality
of their extended class values.
By Fubini's theorem, almost every pair of equal values under product
Lebesgue measure comes from common level sets of positive measure.
Indeed for each first coordinate the section in the second coordinate
is a level set, and there are at most countably many levels of positive
measure. Absolute continuity transfers this to the pair marginal of
\(\lambda\).
On each side of the separator, monotonicity makes a level set an
interval. Away from the endpoints of the positive-length level sets
we can therefore choose rational neighbourhoods of \(p,q\) whose four
boundary distances to the separator lie in one equivalence class.

Make an affine change taking the outermost quantile values of these
two neighbourhoods to \(0\) and \(1\). At rational ranks the new
quantiles have limits by
the ratio subsequence. Extend these monotonically, allowing infinite
values. The normalisations form a countable family, so we may exclude
the jumps and the ends of plateaux for all of them at once.
Comparability to the separator on opposite sides keeps the images of
\(p,q\) bounded and a positive distance apart.
A plateau containing either rank would give a smaller neighbourhood
whose width tends to zero while the gap stays positive, contrary to
the positive cross ratio. Hence the remaining rank cannot share either
image by monotonicity. Its own limit may be infinite.
Choose a projective chart whose pole avoids the three limits.
Monotonicity in the preceding chart and continuity at the chosen ranks
now give three small rational rank neighbourhoods whose images lie in
fixed disjoint compact intervals for all large \(m_0\). This works also
at an infinite limit by taking a sufficiently far tail before changing
charts. The box has positive limiting mass. Keep only its edges with
one common matching of parts to intervals, passing to a subsequence
to fix this matching. Delete unused vertices before changing charts,
so no retained point meets the pole. Affine rescaling gives \eqref{eq:interval}.
A fractional linear change of abscissa is realised in the plane by
dividing the ordinate by the same denominator.

\step{Proof of the claim, reduction to relative collapse}
Suppose the claim fails. Along a subsequence we can retain
\(\gg N^2\) such edges with one fixed matching of parts to intervals,
even though all three cross ratios tend to zero. Delete unused vertices.
Each interval contains \(\gg N\) distinct abscissas by pair uniqueness.
View the projective circle as angles modulo \(\pi\). A projective map
can take a chosen interior point of each interval to one of three equally
spaced points, since any ordered triple of distinct projective points
can be sent to \((0,1,\infty)\) by a fractional linear map
\cite[proof of Lemma~7.1]{Sar}.
Take a subsequence on which all arc endpoints converge.
Each arc avoids the interior points of the other two, so its length
is bounded by two thirds of the circumference.
For an arc whose limiting length is positive, the absolute determinant
of unit endpoint representatives is the sine of its angular length
and stays bounded away from zero.
Two such arcs would have cross ratio bounded below, since each denominator
determinant has modulus at most one. At least two arcs therefore shrink.
After fixing two shrinking arcs by subselection, use the remaining
arc as the middle one. Put the pole half a circumference away from
its chosen point. The middle arc extends at most a third of the
circumference on either side, and eventually the pole misses all three.
In that chart send the inner endpoints of the shrinking arcs to \(0,1\)
by an affine map. They have distinct limits before this last rescaling,
so in the notation of \eqref{eq:rel} we have \(a,c\to0\).
If \(u\to0\), the chosen middle point keeps \(v\) away from zero, and
\[
                        \frac{a}{a+u}\frac{v-u}{v}\longrightarrow0
\]
is the cross ratio condition for the left two intervals. It implies
\(a/u\to0\). If \(u\) stays away from zero this conclusion is immediate.
Reflection gives \(c/(1-v)\to0\) at the right. Thus \eqref{eq:rel}
holds with \(\alpha\to0\).
Lemma~\ref{lem:relative} concerns one fixed finite family, whereas our
families grow. We next isolate many families of bounded size.

\step{Localisation in the dual plane}
Dualise \((x_i,y_i)\) to \(t=y_i-sx_i\) in the \((s,t)\)-plane.
Selected edges give different intersection points.
Continue to denote the number of lines by \(m_0\asymp N\).
Discard selected intersections incident to more than \(T\) lines.
This costs at most \(\binom{m_0}2/\binom T2\) edges, by counting pairs of
lines. Fix \(T\) large enough that \(\gg N^2\) selected intersections remain.

Fix a sufficiently large integer \(R\) before taking \(N\to\infty\).
Enclose all intersections in the interior of a large rectangle, using
a generic vertical direction for which no line is vertical and no two
distinct intersections are vertically aligned. Choose the rectangle so
that boundary vertices of the clipped arrangement also have distinct
horizontal coordinates, except for the two corners on each vertical
side, and avoid all verticals through interior intersections. This can
be done by choosing top and bottom first and then placing the sides
beyond all crossings with them.
Sample \(r=\lceil C_1m_0/R\rceil\) original lines uniformly without
replacement, where \(C_1\) is a large constant.
From each vertex of the clipped arrangement, including the intersections
on the horizontal sides, extend vertical walls inside the rectangle
to the next sampled line or boundary.
The arrangement has \(O(r^2)\) edges and vertices, giving \(O(r^2)\)
open trapezoids, including triangles.

A retained intersection \(p\) lies on a sampled line with probability
at most \(Tr/m_0\) by the union bound. Otherwise no wall can pass
through it by the choice of vertical direction and rectangle, so it
lies in a unique open trapezoid.
Let \(J_p\) count the original lines entering its interior, and set
\(J_p=0\) if \(p\) is on a sampled line. Then
\begin{equation}\label{eq:cut}
                      \mathbb E J_p\le 4(m_0-r)/(r+1).
\end{equation}
Indeed, adding a uniform unsampled line that enters the trapezoid must
change it or put \(p\) on a line.
In reverse, delete one of \(r+1\) sampled lines uniformly.
If \(p\) is on a line, at most one deletion removes it from all lines.
Otherwise protect the lines giving the top and bottom of its trapezoid.
A vertical wall comes from a corner of this face on the top or bottom,
so at most one further line is needed per wall. A side of the rectangle
needs none. At a multiple intersection retain the adjacent lines bounding
the face there. They preserve this corner and the wall.
Deleting any other line cannot introduce a new arrangement vertex
or let a new wall through the protected top or bottom. Thus the open
trapezoid containing \(p\) stays unchanged.
Thus at most four deletions can contribute to the reverse event.
Equating the two sampling orders yields
\(\mathbb E J_p/(m_0-r)\le 4/(r+1)\), proving \eqref{eq:cut}.

Choose \(C_1\) large and then \(R\) sufficiently large compared with \(C_1T\).
The chance of missing the desired condition is at most
\(Tr/m_0+4/C_1\), by \eqref{eq:cut} and Markov's inequality. This is
below \(1/2\) for all sufficiently large \(N\). By averaging, one sample
places \(\gg N^2\) retained intersections in open trapezoids entered by
at most \(R\) original lines. There are \(O(N^2/R^2)\) trapezoids in all.
Those with fewer than a sufficiently small constant times \(R^2\)
retained intersections account for at most half this total. Each good
trapezoid contains at most \(\binom R2\) intersections, so
\(\gg N^2/R^2\) of them contain \(\gg R^2\) retained intersections each.
Both implicit lower bounds are independent of \(R\).

\step{Transfer to the original plane}
Use as local edges just those retained intersections in one such open
trapezoid. Their incident lines give at most \(R\) vertices.
For fixed \(R\) only finitely many coloured tripartite patterns are
possible up to renaming vertices.
Every pattern occurring infinitely often admits a sequence of realisations
as in \eqref{eq:rel} with \(\alpha\to0\).
Lemma~\ref{lem:relative} gives a member accounting for \(\gg R^2\) edges
with a constant and a threshold on \(R\) independent of the pattern.
The finitely occurring patterns disappear for sufficiently large \(N\).

Write \(K_0\) for the closed trapezoid in the original dual coordinates.
Any line touching this polygon without entering it must support a
face of dimension zero or one and hence contains a vertex.
At most two red lines pass through each vertex by general position.
Thus at most \(R+8\) red lines meet \(K_0\).
The corresponding red points are exactly the red points in the strip
\[
        \min_{(s,t)\in K_0}(sx+t)\le y\le\max_{(s,t)\in K_0}(sx+t).
\]
Indeed the image of a convex polygon under the linear functional
\((s,t)\mapsto sx+t\) is the entire interval between its extrema.
These extrema are attained at vertices. Each of the at most four
affine functions can be maximal or minimal only on an interval for
each role, and positive area makes the gap strictly positive.
Each local member lies in a global member by the inclusion preceding
\eqref{eq:mon}. The selected edges from different open trapezoids are
disjoint. Apply \eqref{eq:local} with \(L_1=9\) and the uniform
positive edge coefficient just obtained, first letting \(N\to\infty\)
and then
\(R\to\infty\). Its left side has a fixed positive lower bound while the
right side tends to zero. This proves the claim.
\end{proof}

\section{The stationary limit}\label{sec:join}

We now prove Proposition~\ref{prop:extract}.
Locate a line in an auxiliary plane by counting points below it and
summing their abscissas. A uniform choice of origin in this plane gives
a stationary local limit. The central issue is to recover the intercept
and slope of a line from these two counts even when many points are tied.

\subsection{The two stationary statements}

A dyadic scale is \(R=2^k\) with \(k\) a nonnegative integer.
For any \(R>0\), write \(\boxR=[-R,R]^2\). Norms of vectors are Euclidean and matrix
norms are the associated operator norms.
A random configuration of located events with marks is \emph{stationary}
if simultaneous translation of their locations preserves its law.
It is \emph{ergodic} if every event invariant up to null sets under
all translations has probability zero or one.
The \emph{intensity measure} on marks assigns to a set of
marks the expected number of corresponding events in a unit square.
Its total mass is the intensity. A mark is any recorded attribute,
for example the abscissas of the vertices of an edge.
Coincident events are counted separately. Stationarity implies that
expected counts in a region equal intensity times area, by uniqueness
of translation-invariant locally finite measure up to scale.

Consider countably many vertices, each with an abscissa \(x_i\) in the
interval of its part as in \eqref{eq:interval}.
Each pair with \(x_i\ne x_j\) has a location \(z_{ij}=z_{ji}\in\RR^2\).
There are selected tripartite edges with pair uniqueness.
The three pairs of a selected edge have the same location, also called
the location of the edge. Translations preserve vertex identifications.
Pair and edge counts are almost surely finite in bounded boxes and
their intensities are finite, with positive edge intensity.
Let \(F_R\) denote the selected edges located in \(\boxR\).

\begin{proposition}[Stationary limit with small local counts]\label{prop:stationary}
Under \eqref{eq:bad} for admissible realisations, there is a stationary
ergodic configuration as above and a deterministic dyadic subsequence
\(R_j\to\infty\) such that almost surely
\begin{equation}\label{eq:small}
                       \mass(F_{R_j})/R_j^2\longrightarrow0 .
\end{equation}
It has the following properties from \cite[Section~8]{Sar}.
All limits in these properties are through \emph{all} dyadic scales.
The estimates hold almost surely with constants independent of the
scale and the vertices, possibly depending on the sample.
\begin{enumerate}
\item[\textup{(i)}] Almost surely there are real heights \(h_i\) making
selected edges collinear in coordinates \((x_i,h_i)\), positive scales
\(H_R\to\infty\) with \(H_{2R}/H_R\to2\), and a real invertible
\(2\times2\) matrix \(\lin\) fixed for this law.
Set \(y_i^{(R)}=h_i/H_R\). For every fixed \(L>0\), only \(O_L(R)\)
vertices have \(|y_i^{(R)}|\le L\).
For \(x_i\ne x_j\), write the line through the normalised points as
\(y=a_{ij}^{(R)}+b_{ij}^{(R)}x\). Uniformly in the indicated range,
\begin{equation}\label{eq:rank}
 \binom{a_{ij}^{(R)}}{b_{ij}^{(R)}}=\lin^{-1}z_{ij}/R+o(1)
                  \qquad(\|z_{ij}\|\le LR).
\end{equation}
Conversely, if both coefficients have modulus at most \(L\), then
\(\|z_{ij}\|=O_L(R)\). The heights and scales need not be stationary.
\item[\textup{(ii)}] For every fixed \(L>0\) and every nonempty bounded
open interval \(J\) with rational endpoints, all but \(o(R)\) vertices
with \(|y_i^{(R)}|\le L\) are incident to \(\gg_{L,J}R\) selected edges
of normalised slope in \(J\). Each fixed vertex eventually satisfies
the same bound.
\item[\textup{(iii)}] Marking each selected edge by the abscissas of
its three vertices, each two-coordinate marginal of the resulting
intensity measure has no point atoms.
\end{enumerate}
\end{proposition}

\begin{proposition}[Representations in the stationary limit]\label{prop:rigid}
Let a stationary ergodic configuration as above satisfy \textup{(i)--(iii)}.
In any event of probability one there is a sample for which, at every
sufficiently large dyadic \(R\), one can choose \(\gg R^2\) edges of \(F_R\)
having one of the representations in Proposition~\ref{prop:finite}.
In case \textup{(a)} the labels are injective in each part.
In case \textup{(b)} the field and set of places are fixed.
The case, constants, field and places may depend on the sample and
are independent of \(R\).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:extract}]
Take the process and subsequence from Proposition~\ref{prop:stationary}.
Apply Proposition~\ref{prop:rigid} to the full-measure event on which
\eqref{eq:small} and property~\textup{(i)} hold.
By \eqref{eq:rank}, the normalised line coefficients of the edges
in \(\boxR\) are bounded. Since \(0\le x_i\le1\), all their vertices
are in a fixed normalised height range and hence number \(O(R)\).
Along the chosen subsequence take the subfamilies supplied by
Proposition~\ref{prop:rigid} as \(E_R\). Equations \eqref{eq:mon} and
\eqref{eq:small} imply \eqref{eq:extract}.
In particular a single sample is fixed before any number field is used.
\end{proof}

The rest of this section proves Proposition~\ref{prop:stationary}.
Section~\ref{sec:rigid} proves Proposition~\ref{prop:rigid}.

\subsection{The projection sweep with long collinear blocks}

We modify the sweep in \cite[Section~8.2]{Sar}.
Use the configurations of Proposition~\ref{prop:sep}, with total size
\(m_0\asymp N\) and affine coordinates \((x_i,y_i)\).
Discard selected edges whose supporting lines contain more than \(T\)
vertices, keeping all vertices.
As in Section~\ref{sec:sep}, at most \(\binom{m_0}2/\binom T2\) edges
are lost, so fixing \(T\) sufficiently large leaves \(\gg N^2\) edges.
Unselected lines may still contain arbitrarily many vertices.

Order the points by increasing \(y_i-sx_i\) as \(s\) runs from
\(-\infty\) to \(+\infty\). The order of a pair changes exactly when
\(s\) equals the slope of its line. Tied points form a consecutive
block and their order reverses. For simultaneous blocks choose any
order between blocks. Within each block perform the reversal by adjacent
exchanges, each moving the larger abscissa ahead of the smaller.
Thus every pair is exchanged exactly once.
Draw a polygonal path from the origin using steps \(e_i=(1,x_i)\)
in the current order. Each exchange raises part of the path and adds
a parallelogram, called a tile.
The initial and final paths follow the lower and upper boundaries of
\[
                  \mathcal Z=\Big\{\sum_i t_i e_i:0\le t_i\le1\Big\}.
\]
Indeed, at a given \(\sum_i t_i\), the extreme ordinates are attained
by allocating coefficients in increasing or decreasing abscissa order.
The tiles therefore have disjoint interiors and fill \(\mathcal Z\).
A tile for \(x_i<x_j\) has area \(x_j-x_i\) and diameter at most
\(2\sqrt2\). The total area is at most the number of pairs.
There are \(\gg m_0^2\) selected edges giving distinct pairs of gap
at least \(\Delta\). Hence \(\operatorname{area}(\mathcal Z)\asymp m_0^2\).
The two boundary paths give perimeter at most \(2\sqrt2\,m_0\).

\step{Locating the pairs}
For a line \(y=\ell(x)\), call the set of points strictly below it
together with any subset of the points on it a \emph{mixed prefix}.
The points preceding the two exchanged items at the instant of their
exchange form a mixed prefix of their actual line.
Define the finite pair locations \(q_{ij}\) by two rules.
\begin{enumerate}
\item For a pair outside all retained edges, use the step sum of this
exchange prefix, the initial vertex of its tile.
\item For the three pairs of a retained edge use the same step sum
over points strictly below the supporting line. This is the path vertex
at the beginning of the whole block before the reversal.
\end{enumerate}
Pair uniqueness makes these rules consistent.
Every point of each tile is within \(O(T)\) of its recorded location.
The second rule only uses the bound on retained supports.
The first allows a block of any length.
Record also the order of all cross-part partners along each vertex,
first by slope and then by exchange order for ties.

\step{Weighted prefixes}
Let \(f\) be a real Lipschitz function on \([0,1]\), so
\(|f(x)-f(x')|\le C_f|x-x'|\) for a fixed \(C_f\). Give the path
vertex of a prefix \(S_0\) value \(\sum_{i\in S_0}f(x_i)\).
Interpolate affinely on each tile to obtain \(G_f^{(m_0)}\).
Whenever a prefix of a given length changes, the ordinate strictly
increases. Thus vertex values are unambiguous. The four values on a
tile satisfy the parallelogram identity and its gradient is
\[
             \frac{(x_j f(x_i)-x_i f(x_j),\ f(x_j)-f(x_i))}{x_j-x_i}.
\]
Both entries are bounded in terms of \(C_f\) and
\(\|f\|_\infty=\max_{[0,1]}|f|\). Since the polygon is convex,
\(G_f^{(m_0)}\) is uniformly Lipschitz.
At a position in a tile, a \emph{cut} consists of its pair line and
the initial prefix of the tile. Any incident tile is allowed.
The function value differs from the prefix sum by at most
\(2\|f\|_\infty\), since the other vertices add at most two terms.
At \(q_{ij}\) we also allow the recorded prefix and line of that pair.
This prefix occurs on a path, so its error is zero.
These bounds are independent of the sizes of unselected collinear blocks.

\step{Taking the local limit}
Choose a centre uniformly in \(\mathcal Z\) and translate it to the
origin. Recenter the functions by subtracting their value at this
centre. The probability that a fixed box reaches outside the translated
polygon is \(O(1/m_0)\) by the perimeter and area bounds. In the
following argument we first let \(m_0\) grow with the box fixed.

\emph{Counts.} For any bounded Borel region \(D\), the expected number
of pair locations in \(D\) is at most
\(\binom{m_0}2\operatorname{area}(D)/\operatorname{area}(\mathcal Z)\).
The same bound holds for selected edges, by assigning one distinct
pair to each. There is a stronger deterministic bound for pairs whose
abscissas differ by at least \(\epsilon>0\). In a fixed box, their
tiles have disjoint interiors, have area at least \(\epsilon\), and
lie inside an enlargement by \(O(T)\). This bounds their number
independently of \(m_0\). Only \(O_{\epsilon,T}(m_0)\) such pairs can
be within any fixed distance of the polygon boundary, by the same
argument in a boundary strip, with the constant also depending on
that distance. Selected edges have gaps at least \(\Delta\). Every
one of their locations farther than two units from the boundary has
probability \(1/\operatorname{area}(\mathcal Z)\) to land in
\([0,1)^2\). Hence their expected count there is bounded below by a
positive constant, and the count itself is uniformly bounded.

\emph{What converges.} Use the recording method of
\cite[Section~8.2]{Sar}. Give events and vertices independent continuous
uniform tags in \([0,1]\), shared across all occurrences of the same
object. In each integer unit square record a list of events ordered by
tag, with locations relative to the square, endpoint tags, parts and
abscissas. Record which pairs form a selected edge. For every two
lists include the finite tables of vertex identifications and of order
comparisons for partners at a common vertex, also within each list.
This keeps distinct occurrences separate when locations coincide.
Include the centred \(G_f^{(m_0)}\) for the countable set of continuous
piecewise affine functions with rational breakpoints and rational values
at those points and at the endpoints. It includes the constant \(1\)
and the identity. For a common domain one may extend each function to
the plane by taking the infimum of its value at a polygon point plus
its Lipschitz bound times distance to that point. This agrees with the
original function by the Lipschitz inequality.

For each square Markov's inequality bounds its list length outside
a set of arbitrarily small probability. At bounded list lengths the
discrete choices are finite and the continuous data belong to compact
sets, using closed squares for locations. Use summable error allowances
over the squares. The centred functions take value zero at the origin,
so Arzel\`a--Ascoli gives compactness for each in the topology of uniform
convergence on compact sets. The resulting countable product of record
spaces is a complete separable metric space, using a disjoint union over
finite lengths for each list or table. Thus the laws are tight.
To see directly that a subsequence converges in law, adjoin one point
at infinity to each
list and table space and use the compact closure of the possible
functions for each test. On this compact metric product, a diagonal
subsequence of integrals on a countable dense set of continuous tests
gives a weak limit by the Riesz representation theorem. The uniform
length bounds in probability exclude all added points almost surely.
The Skorokhod representation theorem \cite[Theorem~4.30]{Kal} now gives
a coupling with almost sure convergence. Denote the limit functions by
\(G_f\). Along a further subsequence every fixed box is eventually
inside the polygon almost surely, by summability of the boundary
probabilities. Restore any unrecorded finite data and centres by
sampling conditionally on their records \cite[Theorem~6.3]{Kal}.
If needed, couple the countably many conditional draws independently
given the records. Each finite centre keeps its uniform marginal law.

\emph{Stationarity.} The expected count bound by a constant times
area passes to the limit by Fatou's lemma on nonnegative continuous
tests of compact support. Thus no fixed rectangle boundary carries
events almost surely. The discrete data in any such rectangle eventually
agree, and all identities and orders are consistent, since consistency
can be checked on finite lists. Independent tags of distinct objects
remain distinct almost surely, by conditioning on each finite untagged
pattern. At fixed translation vectors, recoding the lists and recentring
the functions therefore commutes with the limit almost surely.
Translating the uniform centre by a fixed vector changes its law by
\(O(1/m_0)\) in total variation, by the boundary estimate. This proves
stationarity of the limit. The uniform count bound for selected edges
passes their positive mean to the limit.

The records with consistent tables form a standard Borel space, since
the consistency conditions are countably many Borel tests. Translation
is a Borel action, obtained by relisting the events in translated
squares and subtracting the function values at the new origin. Decompose
the limit into ergodic laws by \cite[Theorem~5.2 with zero cocycle]{GS}
for the group \(\RR^2\). Finite intensities persist on almost every
component, and those with positive edge intensity have positive total
probability. We work on almost every such component in the next
subsection. For Section~\ref{sec:uncond} we keep the original joint
law, so the finite centres there are still uniform.

\subsection{Recovering the line parameters}

We prove property~\textup{(i)} before deleting any low-degree vertices.
The argument uses the three order comparisons of \cite[Section~8.3]{Sar}.
We give the details of the comparisons because a mixed prefix need
not determine the strict order of two lines.

\step{A vector measure from the sweep}
Write \(\Pi\) for the intensity measure of pairs, marked by their
abscissas in increasing order, allowing equality in the limit for now.
Write \(\mathcal T\) for the intensity measure of the three ordered
abscissas of selected edges.
We use spatial averages over dyadic dilates of rectangles of positive
area with sides parallel to the axes. The pointwise ergodic theorem
of Lindenstrauss \cite{Lin} applies. Indeed, for each fixed rectangle
the proportion changed by a bounded translation tends to zero. The
union of the differences of the current dilate with all earlier ones
lies in a box of side \(O(R)\), of area comparable to that of the
current dilate. These are the F{\o}lner and tempering conditions.
For counts, average the count in a unit square and compare with slightly
smaller and larger dilates as in \cite[Section~8.1]{Sar}. It suffices to
use a countable family of rational rectangles and tests, with other
rectangles obtained by approximation.

For each test \(f\) in our countable class there is a fixed vector
\(g_f\in\RR^2\) on this component such that, almost surely, locally
uniformly in \(z\in\RR^2\),
\begin{equation}\label{eq:slope}
                     R^{-1}G_f(Rz)\longrightarrow g_f\cdot z .
\end{equation}
Here is a proof using unit increments. For each of the two coordinate
unit vectors \(e\), set \(g_f\cdot e=\mathbb E[G_f(e)-G_f(0)]\).
The process of increments \(G_f(z+e)-G_f(z)\) is bounded and stationary.
Take a locally uniform subsequential limit \(G\) of the rescaled functions,
available by the common Lipschitz bound. For a rational rectangle \(D\),
\[
 \int_D \bigl(G_f(Rz+e)-G_f(Rz)\bigr)\,dz
       \longrightarrow \operatorname{area}(D)\,g_f\cdot e .
\]
On changing variables, the same integral is \(R\) times the difference
of the integrals of \(R^{-1}G_f(Rz)\) over \(D+e/R\) and \(D\).
Cancellation leaves two strips of width \(1/R\), so its limit is the
difference of the integrals of \(G\) along the two opposite faces.
Divide by the common face length and shrink that length to zero.
Continuity gives a change of \(t\,g_f\cdot e\) along every segment of
length \(t\) in direction \(e\). Since \(G(0)=0\), this identifies
every subsequential limit and proves \eqref{eq:slope}.

There is a finite two-component signed measure \(\mathcal M\) on
\([0,1]\) satisfying
\begin{equation}\label{eq:det}
  g_f=\int f\,d\mathcal M,\qquad
  d\Pi(x,x')=\det(d\mathcal M(x),d\mathcal M(x'))\quad(x<x').
\end{equation}
Here vectors inside a determinant are taken as rows, and the measure determinant
means the difference of the two products of component measures in
the indicated order. We follow the area argument of
\cite[Section~8.3]{Sar}. The oriented area of one tile under the two
finite functions \(G_f^{(m_0)},G_g^{(m_0)}\) is
\(f(x_i)g(x_j)-f(x_j)g(x_i)\) for \(x_i<x_j\).
Its modulus is at most a constant times the tile area by the gradient
bounds. Replacing integration over a square of side \(R\) by a sum over
recorded pair locations costs \(O_{f,g,T}(R+1)\).
Indeed all affected tiles lie in a boundary strip of width \(O(T)\)
and have disjoint interiors, regardless of how thin they are.
On each tile intersected with the square, the signed image area equals
the boundary integral of the first function against the differential
of the second, by the polygon area formula. Interior sides cancel.
First take the local limit with the square \([0,R]^2\) fixed, then
divide by \(R^2\) and use \eqref{eq:slope} as \(R\) grows.
Both passages in the boundary integral follow by uniform convergence
and the common Lipschitz bounds on the fixed or rescaled sides.
Indeed, an error in the first function is bounded by its supremum norm
times the variation of the second. Integration by parts handles an error
in the second. Spatial averaging of the pair sum now gives
\[
 \det(g_f,g_g)=
        \int\big(f(x)g(x')-f(x')g(x)\big)\,d\Pi(x,x').
\]
For the constant and identity tests, \(g_1=(1,0)\) and
\(g_{\mathrm{id}}=(0,1)\), since the corresponding prefix sums are
the two location coordinates. With \(g=\mathrm{id}\) the right side
integrates \(f\) against a finite signed measure giving the first entry
of \(g_f\). With \(g=1\) it gives the negative of the second entry.
Use those two measures to define \(\mathcal M\), with this sign correction.
The displayed identity identifies its determinant with the antisymmetric
extension of \(\Pi\) off the diagonal, since finite sums of products of
our tests approximate continuous functions on the square by bilinear
interpolation. Restriction to \(x<x'\) proves \eqref{eq:det}.

\step{Three directions}
Write \(\mathcal M=\psi\,|\mathcal M|\), where \(|\mathcal M|\)
is total variation and \(\psi\) is its unit vector density, defined
almost everywhere. These densities can be chosen measurably across
components by taking limits of the ratios of vector mass to total
variation on refining dyadic intervals, using martingale convergence
\cite[Chapter~4]{Dur}. Conditionally on the component draw
\((X_1,X_2,X_3)\) independently of the sample from \(\mathcal T\)
divided by its total mass. We may fix a typical draw on each fixed
component. We keep the joint law when averaging across components.
Pair uniqueness implies that each corresponding pair marginal of
\(\mathcal T\) is dominated by \(\Pi\).
By \eqref{eq:det} each such marginal has a density bounded above
by \(\det(\psi(x),\psi(x'))\) relative to
\(|\mathcal M|\otimes|\mathcal M|\) on \(x<x'\).
Consequently almost surely the points
\((X_i,\psi_i)\), with \(\psi_i=\psi(X_i)\), belong to the support
(the set of points all of whose neighbourhoods have positive measure) of
the image of \(|\mathcal M|\) under \(x\mapsto(x,\psi(x))\), and
\(\det(\psi_i,\psi_j)>0\) whenever \(i<j\).
Consequently \(\psi_2=\alpha\psi_1+\beta\psi_3\) for \(\alpha,\beta>0\).
For \(u,v\in\RR\), define \(w_{uv}\in\RR^2\) by
\[
               \alpha\psi_1\cdot w_{uv}=u,\qquad
               \beta\psi_3\cdot w_{uv}=v .
\]
These equations define an invertible linear change of variables.

In each translated finite configuration take the cut \(\ell_0\)
at the origin from the first incident tile in exchange order. Use it
at every scale. We write \(\ell\) also for the affine function of a cut.
For an allowed cut \(\ell\) at \(Rw_{uv}\) put
\[
 \vartheta=\frac{X_2-X_1}{X_3-X_1},\qquad
 \mathcal P_{uv}=(1-\vartheta)(\ell-\ell_0)(X_1),\qquad
 \mathcal Q_{uv}=\vartheta(\ell-\ell_0)(X_3).
\]
Then \(\mathcal P_{uv}+\mathcal Q_{uv}=(\ell-\ell_0)(X_2)\).
We suppress the dependence of these values on the finite configuration,
scale and choice of cut.

\step{Comparisons for mixed prefixes}
Suppose \(\psi_i\cdot(z'-z)>0\).
In every neighbourhood of \(X_i\) there is a nonnegative rational
piecewise linear test \(f\) supported there with \(g_f\cdot(z'-z)>0\).
Indeed the support property gives a positive part of the signed measure
\((z'-z)\cdot\mathcal M\) in that neighbourhood. Regularity and uniform
approximation give the test.
By \eqref{eq:slope} and the local convergence of the finite functions
to \(G_f\), for large \(R\) and then sufficiently large \(m_0\) the
weighted prefix count increases by at least a positive multiple of
\(R\) from \(Rz\) to \(Rz'\). The bounded interpolation errors do not
affect this conclusion. It also holds for positions converging to \(z,z'\)
in the rescaled coordinates.

Some point near \(X_i\) therefore enters the second prefix.
At that abscissa the second cut is \emph{at least as high} as the first,
since every prefix contains all points strictly below its cut and no
point strictly above it.
This weak inequality suffices. Let \(P',Q'\) denote the changes in
\(\mathcal P,\mathcal Q\) from the first position to the second.
The two cut differences at \(X_1,X_3\) are \(P'/(1-\vartheta)\)
and \(Q'/\vartheta\). Hence the slope difference is at most
\(O_\Delta(|P'|+|Q'|)\) in absolute value. Moving from the entering
abscissa to \(X_i\) costs at most \(\epsilon\) times this bound when
the neighbourhood has radius \(\epsilon\). Letting \(\epsilon\)
decrease gives the following three comparisons along converging
sequences of rescaled positions in the order of limits just specified.
A strict increase of the limiting \(u\) implies
\[
                  P'\ge -o(1)(|P'|+|Q'|).
\]
For a strict increase of \(v\) the same lower bound holds for \(Q'\),
and for a strict increase of \(u+v\) it holds for \(P'+Q'\).

To rule out zero normalisation, compare \((0,0)\) with \((1,1)\) in
the \(u,v\) coordinates. The increase is positive in all three directions.
Choose one of the two red intervals and a test supported close enough to
its chosen abscissa to see only red vertices.
If the two cuts were identical, their prefixes could differ there on
at most two vertices by red general position. This contradicts the
positive linear increase in the weighted count.
Hence, choosing at \(Rw_{11}\) the first incident tile in exchange order,
\[
                    H_{m_0,R}=\max\{|\mathcal P_{11}|,|\mathcal Q_{11}|\}>0
\]
for sufficiently large \(R\) and then sufficiently large \(m_0\).

\step{Uniform recovery}
Take any closed disc \(\mathcal U\) in the parameter plane with both
\((0,0)\) and \((1,1)\) interior. Here we use the order lemma
\cite[Lemma~8.2]{Sar}. On such a disc, bounded pairs of functions
satisfying the three preceding asymptotic comparisons along every
two convergent sequences approach the identity uniformly after
division by the larger absolute component at \((1,1)\).
The functions must vanish at the origin and be nontrivial. The lemma
also covers multiple values at a position. In that case one needs
zero among the possible values at the origin, together with the same
comparisons for arbitrary choices of values.
In our setting the finite collections of allowed cuts are bounded
on \(\mathcal U\), and we obtain
\begin{equation}\label{eq:uniform}
 \lim_{\substack{R\to\infty\\R\ {\rm dyadic}}}\limsup_{m_0\to\infty}
 \ \sup_{\substack{(u,v)\in\mathcal U\\\text{allowed cuts}}}
       \left\|\frac{(\mathcal P_{uv},\mathcal Q_{uv})}{H_{m_0,R}}-(u,v)\right\|=0 .
\end{equation}
For clarity, if this iterated limit failed, choose bad scales \(R_j\),
then use local convergence at each fixed \(R_j\) to choose a finite
configuration still exhibiting the discrepancy. Require at the same
time that on \([-jR_j,jR_j]^2\) the finite centred function differs
from its local limit by at most \(R_j/j\) for each of the first \(j\)
tests in a fixed enumeration. This is possible since \(R_j\) has
already been fixed at this step.
The preceding comparisons apply along that diagonal sequence, one fixed
test at a time, contradicting the order lemma.

Define the invertible matrix \(\lin\) by the requirement that
\(z=w_{uv}=\lin(a,b)^{\mathsf t}\) when
\[
       (1-\vartheta)(a+bX_1)=u,\qquad \vartheta(a+bX_3)=v .
\]
It is fixed given the component and the independent draw.
By \eqref{eq:uniform}, the cut at \(Rz\), minus \(\ell_0\) and divided
by \(H_{m_0,R}\), equals \(a+bx+o(1)\) uniformly for \(z\) in compact
sets and \(0\le x\le1\), in the same order of limits.
At the point \(2Rw_{11}=Rw_{22}\) the same tile is chosen at both
scales. Use \eqref{eq:uniform} on a disc also containing \((2,2)\).
Taking the larger absolute component gives
\(H_{m_0,2R}/H_{m_0,R}=2+o(1)\) in the same iterated limit.

\step{Both bounds in property~\textup{(i)}}
For fixed \(L\), use cuts at \(R\lin(\pm(2L+2),0)^{\mathsf t}\).
After normalisation they bracket the height interval \([-L,L]\) with
strict slack for every abscissa in \([0,1]\).
Their mixed prefixes are nested. The difference in their sizes is
\(O_L(R)\) by the first location coordinate and the bounded interpolation
error. Every vertex in the height interval belongs to this difference.
A line with both coefficients bounded by \(L\) is also strictly between
these cuts. Its mixed prefix, as well as the central prefix, is between
the two bounding prefixes. Since each step has bounded length, its
prefix sum lies within \(O_L(R)\) of the central one. For a recorded
pair the prefix sum is the recorded location before translation, and
the central prefix sum differs from the centre by at most \(2\sqrt2\).
This proves the reverse bound for finite pair locations.

Beyond some dyadic \(R_0\), for every fixed dyadic \(R\) the ratio
\(H_{m_0,2R}/H_{m_0,R}\) eventually belongs to \([3/2,5/2]\) as
\(m_0\) grows. Use \(H_{m_0,R_0}\) as the common unit of vertical
distance after subtracting \(\ell_0\). For each fixed \(R\ge R_0\)
the ratio to this common unit lies eventually between the corresponding
powers of \(3/2\) and \(5/2\). Diagonal extraction therefore gives
\[
              H_{m_0,R}/H_{m_0,R_0}\to H_R,\qquad
              H_R\to\infty,\qquad H_{2R}/H_R\to2 .
\]
The second limit follows from the lower ratio bound, and the third
from the iterated estimate above. Values at the finitely many smaller
scales may be chosen arbitrarily positive.

Every observed vertex occurs on some recorded pair cut in a bounded
box. Use \eqref{eq:uniform} at one fixed sufficiently large scale
containing that box. The preceding ratio bounds show that the adjusted
height of this vertex in the common unit stays bounded as \(m_0\) grows.
Pass diagonally to heights \(h_i\) for all observed vertices.
These choices may be made measurably. Enumerate the records by boxes
and tags and the scales in increasing order. Take the first admissible
\(R_0\) and, for each successive bounded sequence, pass to the first
successive indices approximating its liminf within \(1/j\) at step
\(j\), then take the diagonal. The tests of eventual bounds use only
countably many scales and finite records. These height witnesses are
auxiliary random variables, kept separate from the stationary marks.

Selected collinearities pass to the limit since the three abscissas
stay separated. Discard pair records of equal limiting abscissa.
If two observed vertices have distinct limiting abscissas, even when
first seen in different boxes, the coefficients of their joining line
converge at any fixed large scale. Choose that scale large enough that
the limiting coefficients are bounded by one, using \(H_R\to\infty\).
The finite reverse bound with \(L=2\) puts their pair in a fixed box,
so the pair is recorded in the limit. We can discard vertices with
no remaining incidences.

To transfer the height count, any finite list with limiting normalised
heights in \([-L,L]\) lies eventually in the finite range for \(L+1\).
The bound there is independent of the list, so it bounds the entire
limiting count. The same slack transfers the reverse bound. For the
forward estimate, the finitely many records in \(\|z_{ij}\|\le LR\)
are approximated within \((L+1)R\). Apply \eqref{eq:uniform} there
before letting \(R\) grow. This proves \eqref{eq:rank} and completes
property~\textup{(i)}.

\subsection{Small local counts and absence of pair atoms}\label{sec:uncond}

Write \(F_R^0\) for all selected edges in \(\boxR\) before the
stationary deletion below. Let \(\mathcal H\) be the union of the ergodic components
of positive edge intensity. In the unconditioned probability space,
for each \(c>0\) we have
\begin{equation}\label{eq:prob}
   \Pr\big(\mathcal H\cap\{\mass(F_R^0)\ge cR^2\}\big)\longrightarrow0
                      \qquad(R\to\infty\text{ dyadically}).
\end{equation}
We prove this form of \cite[Lemma~8.3]{Sar} using the red count
\eqref{eq:local}.

Suppose the probability is at least \(p_0>0\) along a sequence of scales.
Discard an exceptional set of probability less than \(p_0/4\) to put
a common upper bound on \(\|\lin\|+\|\lin^{-1}\|\) in \(\mathcal H\).
Use \eqref{eq:uniform} in the finite configurations \emph{before}
the diagonal extraction of heights.
For all sufficiently large scales in this sequence, with probability
at least \(p_0/2\), the following holds eventually as \(m_0\to\infty\).
The pattern \(F_R^0\) occurs in the finite box of radius \(2R\) at
the sampled centre. Indeed, a common bound on the matrix and its inverse
lets us apply \eqref{eq:uniform} on one fixed disc for this box.
The factors \(\alpha,\beta\) also cause no loss of uniformity here,
since \((u,v)\) are the two weighted evaluations of \(\lin^{-1}z\),
with weights between zero and one. The bracketing argument thus works
with a common \(L\) and a common bound on the number of vertices divided
by \(R\). A strip between two affine graphs over \([0,1]\) contains
the vertices of the pattern and at most \(O(R)\) vertices in all.
These assertions follow from eventual
agreement of the finite patterns and the fact that the probability
that \(R\) is below the sample-dependent threshold tends to zero.
By \eqref{eq:mon} the box therefore contains \(cR^2\) or more edges
assigned to a common global member in that strip.

For fixed \(R\), define finite success by the existence of this many
edges in the box, belonging to one global member and satisfying this
strip bound. This is measurable. There are finitely many edge subsets,
and for each subset the strip condition is independent of the centre.
Fatou's lemma for the indicators gives probability at least \(p_0/3\)
of finite success for every sufficiently large \(m_0\).
The unconditioned finite centre is uniform, so successful centres occupy
area \(\gg m_0^2\).
Take a maximal disjoint collection of their boxes of radius \(2R\).
Boxes with twice that radius cover all successful centres.
Thus we obtain \(\gg m_0^2/R^2\) edge-disjoint families as in
Proposition~\ref{prop:local}, since each edge has just one location.
Taking \(m_0\to\infty\) and then \(R\to\infty\) in \eqref{eq:local}
contradicts \eqref{eq:bad}. This proves \eqref{eq:prob}.

Choose a deterministic dyadic subsequence \(R_j\) on which the probabilities
in \eqref{eq:prob} with \(c=1/j\) are summable.
The Borel--Cantelli lemma gives \(\mass(F_{R_j}^0)/R_j^2\to0\)
almost surely on \(\mathcal H\), hence also on almost every component
therein. If a two-coordinate marginal of \(\mathcal T\) has a point
atom on one such component, spatial averaging on that component gives
\(\gg R^2\) edges of \(F_R^0\)
with the same two limiting abscissas for all large dyadic \(R\).
On the projective circle the two atom coordinates bound two arcs.
Place the pole in the arc disjoint from the third interval, and use
affine rescaling to send the two coordinates to \(0,1\).
The third interval is now a compact subset of \((0,1)\).
For each fixed \(R\) the approximating finite realisations of this
subfamily meet the hypotheses of Lemma~\ref{lem:collapse}.
By \textup{(i)} these edges involve at most a sample-dependent
constant times \(R\) vertices. Lemma~\ref{lem:collapse} therefore yields
a positive lower bound for \(\mass(F_R^0)/R^2\) at every sufficiently
large dyadic scale, contradicting the subsequence just obtained.
This proves \textup{(iii)}. Individual abscissa marginals may still have atoms.

\subsection{Giving each slope interval positive degree}

Fix one component and one draw of \((X_1,X_2,X_3)\) for which the
preceding conclusions hold almost surely. From here on all intensities
refer to that component until we explicitly change the law.
We adapt \cite[Section~8.5]{Sar}. The aim is to keep positive edge
intensity while making the degree bound in \textup{(ii)} hold even
for each fixed surviving vertex. We count using a list of partners
that will remain unchanged throughout the deletion.

\step{Counting partners}
We use \cite[Lemma~8.1]{Sar}. It requires the stationary ergodic
configuration of pairs, positive edge intensity and \textup{(i)}.
For any stationary assignment of compact metric marks, on an ergodic
component of the marked law let \(U_i\) be the vertex mark, including
\(x_i\) as a coordinate. Initially \(U_i=x_i\).
There is a finite measure \(\mu\) on these data charging each part, with
\begin{equation}\label{eq:prod}
 \frac1R\sum_i\delta_{(U_i,y_i^{(R)})}\ \longrightarrow\ \mu(dU)\,dy,
 \qquad
 d\Pi_U(U,U')=\frac{x'-x}{|\det\lin|}\,\mu(dU)\mu(dU')\quad(x<x').
\end{equation}
Here \(x,x'\) are the abscissas in \(U,U'\), \(\delta\) denotes unit
point mass and \(\Pi_U\) is the pair intensity with these marks.
Convergence is against continuous compactly supported tests.
Indeed, for any subsequential limit of the first measure, its product
with itself off \(x=x'\) is determined by all recorded pairs.
Both directions of \eqref{eq:rank} allow the change from pair locations
to coefficients and then to heights \((a+bx,a+bx')\), of Jacobian \(x'-x\).
Each cross-part product thus has Lebesgue factors in both heights.
Integration over one unit height interval gives a Lebesgue factor in
each part separately. The three cross-part products are nonzero by
positive edge intensity. Knowing all three pairwise products of
positive numbers determines the three numbers. Applying this first
to the total masses and then dividing out one known mass determines
the restrictions to all marks, giving uniqueness.

Count a cross-part pair once at each endpoint, as two ordered incidences.
The recorded orders along each vertex remain in nondecreasing slope order,
since adjustment of heights subtracts a common affine function and scales
positively. Across parts the limiting abscissas stay separated.
For \(|y_i^{(R)}|\le L\) and a nonempty bounded open interval \(J\),
the number of partners in other parts giving normalised slope in \(J\)
is \(\asymp_{L,J}R\), all at locations \(O_{L,J}(R)\) from the origin.
The upper bound follows from \textup{(i)}.
For the lower bound use \eqref{eq:prod} in another part.
For a partner with abscissa \(x'\), admissible heights range over
\(y_i^{(R)}+(x'-x_i)J\), an interval of length at least \(\Delta|J|\),
where \(|J|\) denotes length. Uniformity follows by passing to a convergent subsequence
of any putative exceptions \((x_i,y_i^{(R)})\) and using a smaller open
slope interval at its limit, with closure inside \(J\). The gap
\(\Delta\) puts all these partners in the required range for the
converging parameters. Thus each fixed vertex has infinitely many
partners on both sides in slope order. Indeed take \(J=(1,2)\)
and \(J=(-2,-1)\) and use \(H_R\to\infty\).
In any bounded range of unnormalised slopes the partner heights are
bounded, so \textup{(i)} gives only finitely many partners.
Consequently each list is doubly infinite, with the recorded order
resolving ties.

\step{Stationary deletion}
Write \(I_0\) for the expected number of entries of these partner
lists located in the unit square, counting both orientations of a pair.
The pair intensity gives a finite upper bound, and the selected
triples give a strictly positive lower bound.
Write \(\Pr^\circ\) for the Palm law on configurations rooted at an
incidence, defined by its expectation on bounded tests \(\varphi\)
\[
 \mathbb E^\circ\varphi=
   \frac1{I_0}\mathbb E
   \sum_{(i,j):\,z_{ij}\in[0,1)^2}
      \varphi\big(\tau_{z_{ij}}\omega_0,(i,j)\big),
\]
where the sum is over cross-part incidences, \(\omega_0\) is the
configuration and \(\tau_z\) moves \(z\) to the origin.
Moving the root one place forward in its list defines a bijection,
with a translation to the new root's position. This operation uses
only the recorded order and is measurable, since being consecutive is
a countable test. Two consecutive roots
may share their position, but remain distinct incidences.
This bijection preserves the Palm law by the transport identity
\cite[Sections~2 and~4]{LT}. For a nonnegative test, let each root send
to its successor the value of the test there. Summing over the integer
translates of the unit square, translation invariance equates the mean
outgoing and incoming masses per unit square. The incoming mass at
each incidence equals its test value because the predecessor is unique.

On each of the three lists at its vertices a selected triple marks
one incidence. At a given vertex it marks the partner with smaller
abscissa among the two others. Distinct marked triples cannot use the
same incidence by pair uniqueness. The mark is erased exactly when
the edge is removed. The order used for averaging is frozen, so deleted
partners still occupy their old places on the list.
Apply Birkhoff's theorem \cite[Theorem~6.2.1]{Dur} to the mark
indicator under the successor and its inverse. Their invariant events
agree, so the forward and backward mark frequencies have the same
almost sure limit, the conditional mean given those events.
Palm null events have expected count zero in every integer unit square,
so the assertion holds at every incidence almost surely.

Fix \(0<\epsilon<\mathcal T([0,1]^3)/I_0\).
At rounds \(l=1,2,\ldots\) simultaneously remove vertices whose
current frequency is below \(\epsilon\), together with their incident
edges. Recompute the frequencies. All these rules commute with
translation, so Birkhoff's theorem applies successively to the updated
mark indicators on the original lists.
Let \(D_l^*\) be the event that the root list is removed at round
\(l\), and \(M_l^*\) the indicator of a mark at the root just before
this round. Since \(D_l^*\) is invariant under the successor, conditioning
on the invariant events gives
\[
         \mathbb E^\circ[\mathbf 1_{D_l^*}M_l^*]
                       \le\epsilon\Pr^\circ(D_l^*).
\]
Every edge removed in round \(l\) is counted at least once on the left
after multiplication by \(I_0\). Summing over the disjoint deletion
events bounds the lost intensity by \(\epsilon I_0\).
The choice of \(\epsilon\) leaves positive edge intensity.
As \(l\to\infty\), the indicators \(M_l^*\) decrease to the final mark
indicator. Conditional monotone convergence, applied to their complements,
gives convergence of their conditional means. Applying Birkhoff's theorem
once more to the final indicator shows that every surviving list has
limiting frequency at least \(\epsilon\), almost surely.

\step{Uniformity over vertices}
Call an incidence on a surviving list exceptional at threshold \(k\)
if some prefix from it in either direction of length at least \(k\)
has mark frequency differing from the final limit by more than
\(\epsilon/2\). Write \(b_k^*\) for its intensity, which tends to zero as \(k\to\infty\)
by bounded convergence under the Palm law. Fix a positive integer \(C_2\) large enough that all incidences
under consideration lie in \(\mathcal B_{C_2R}\), by the partner bound
for \(L,J\). Spatial convergence
may be required for every positive integer \(C_2\) at once.
The number of exceptions at threshold \(\lfloor\sqrt R\rfloor\) is eventually
bounded by the number at any fixed threshold \(k\).
After division by \(R^2\) the latter tends to \(4C_2^2b_k^*\) by spatial
averaging. Letting \(k\to\infty\) gives \(o(R^2)\) exceptions.
For each surviving vertex in the height range, the consecutive sublist
for \(J\) has length \(\gg R\). From a nonexceptional position count
to both ends, losing at most \(2\sqrt R+1\) terms from short pieces
and possible double counting. The other pieces have mark frequency
at least \(\epsilon/2\), giving \(\gg R\) distinct surviving triples.
Only \(o(R)\) lists can have their entire sublist exceptional, since
the lists use disjoint ordered incidences.

For a fixed surviving vertex use a fixed incidence as origin.
The offset of either endpoint of the sublist from this origin is \(O(R)\).
Indeed the fixed incidence has normalised slope tending to zero, so a
single bounded slope interval eventually covers it and the entire sublist.
Differences of prefix counts thus have error \(o(R)\), giving the same
lower bound for the fixed vertex.

Taking the countable intersection over rational intervals and positive
integer height bounds proves \textup{(ii)}.
The deletion rule commutes with translations. The resulting law is
therefore stationary and ergodic, since an invariant event pulls back
to an invariant event of the original process. Keep every pair of
surviving vertices with distinct abscissas. Properties \textup{(i)}
and \textup{(iii)} persist by restriction. Since \(F_R\subseteq F_R^0\),
\eqref{eq:mon} gives \eqref{eq:small} on the same deterministic subsequence.
This proves Proposition~\ref{prop:stationary}.

\section{From stationary rigidity to the two representations}\label{sec:rigid}

We now prove Proposition~\ref{prop:rigid}. Fix any event of probability
one for the original law. The task is to find one sample in this event.
We shall add random marks and sometimes retain just one connected
component. Each time we add marks we keep the underlying sample as part
of the probability space. An event of full measure still holds on almost
every ergodic component of the extension, by disintegration.

Here is the precise use of \cite{Sar}. We apply its Lemma~9.2,
Theorem~9.5 and Proposition~9.6 to the stationary system. We then follow
the proof of its Lemma~10.2 up to the projection onto affine functions,
or, in the other case, Sections~10.2--10.3 up to the construction of unit
coefficients. Neither step uses colours. For the resulting finite
families we need the red conclusion of Proposition~\ref{prop:finite},
so we stop before either grid estimate in that paper.

\subsection{Lifts and the rigidity input}

A \emph{scalar lift} is a function \(i\mapsto u_i\in\RR\) satisfying,
on each selected edge ordered by \(x_i<x_j<x_k\),
\begin{equation}\label{eq:lift}
           u_j=(1-\theta_{ijk})u_i+\theta_{ijk}u_k,\qquad
           \theta_{ijk}=\frac{x_j-x_i}{x_k-x_i}.
\end{equation}
Let \(\mathcal K\) be the vector space of lifts with
\(\sup_i|u_i|<\infty\). It contains the constant lift \(1\) and
the abscissa lift \(x=(x_i)_i\). The height vector is also a lift,
by \textup{(i)}. A connected component below always refers to the
graph joining vertices on a common selected edge. We use
\emph{ergodic component} for a component of a probability law.

\step{Finite-dimensionality and choice of component}
Fix \(0<\epsilon_0<\Delta/100\). At dyadic scale \(R\), take vertices
of \(|h_i|\le H_R\) on the two outer intervals and
\(|h_i|\le(1-\epsilon_0)H_R\) on the middle interval.
Use exactly the retained windows of \cite[Lemma~9.2]{Sar}, including
all selected edges within them. That lemma gives \(\dim\mathcal K<\infty\).
It removes \(o(R)\) vertices from the indicated ranges and eventually
retains every fixed vertex. For each retained vertex there are two bounded intervals of slopes,
with a uniform positive gap between them. Each interval accounts for
\(\gg R\) incident edges that stay inside the retained window. For an outer vertex with \(|h_i|\ge(1-3\epsilon_0)H_R\)
the partners may be required to satisfy
\(|h|\le(1-2\epsilon_0)H_R\).

To check the inputs, \textup{(i)} bounds the window size by \(O(R)\).
For outer vertices at normalised height of modulus at least \(1/2\),
take two separated rational slope intervals with magnitudes between
\(1/8\) and \(1/4\), choosing the sign towards height zero.
The partners move inward by at least \(\Delta/8\).
Elsewhere two small intervals in \((0,\epsilon_0/2)\) suffice, since
the partners of middle vertices are in the outer parts.
Property~\textup{(ii)} controls the exceptions for this finite list.
Losing \(o(R)\) vertices costs any one vertex at most \(o(R)\) edges
by pair uniqueness. These are the window and degree conditions used
in the rank argument of that lemma.

The indicators of distinct connected components are linearly independent
bounded lifts, so there are only finitely many components.
Choose one uniformly, mark it and take an ergodic component of the
resulting law as in \cite[Section~9.1]{Sar}. The unmarked law is
unchanged almost surely. Indeed its projections from the decomposition
are stationary and average to an ergodic law, which is an extreme point
of the stationary laws. Equivalently, spatial averages for a countable
determining class have their original almost sure values on almost
every component. Retain just the marked connected component with all
its unequal-abscissa pairs. Each vertex has an edge by \textup{(ii)},
and every edge through a retained vertex stays in the component.
Thus \textup{(i)--(iii)} persist. Edge intensity is positive, since zero
intensity would leave every integer unit square empty almost surely.
Use the window construction again on this connected restriction.

On this restriction let \(r=\dim\mathcal K\).
Use the stationary choice of basis from \cite[Section~9.1]{Sar}.
Keep \(1,x\) and draw the other \(r-2\) lifts independently from
normalised volume on the supremum norm unit ball of \(\mathcal K\).
Each successive proper span has volume zero. The normalised volume is
independent of the chart used to compute it. For measurability one can
project the ball onto finite vertex lists. These projections are decreasing
limits of compact projections for finite systems of equations with
coordinates in \([-1,1]\), by compactness of the countable product.
The first projection of full dimension in a measurable enumeration
gives a chart, and the maximum dimension of the projections is \(r\).
In particular \(r\) is invariant and almost surely constant.
Take an ergodic component of this marked law. Denote the vector of
basis values at \(i\) by \(U_i=(1,x_i,\ldots)\in\RR^r\), viewed as
a column, and use \(\mu\) from \eqref{eq:prod} for these compact marks.

\step{The precise rigidity statement}
Append the height to obtain the column \(V_i=(U_i,h_i)\in\RR^{r+1}\).
A finite subsystem consists of finitely many vertices together with
a selection of their edges. On each edge \((i,j,k)\) form the matrix
whose three rows are the transposes of \(V_i,V_j,V_k\).
An infinitesimal motion assigns velocities to the vectors so that
every \(3\times3\) minor of each such matrix has zero first derivative
when the velocities are applied.
It is projective if its velocities have the form
\(\mathsf B V_i+t_i V_i\) for a common linear endomorphism \(\mathsf B\)
and individual scalars \(t_i\).
By \cite[Theorem~9.5 and Proposition~9.6]{Sar}, almost surely the following
hold on the connected marked system.
\begin{enumerate}
\item Every infinitesimal motion of every sufficiently large retained
window is projective.
\item The space of all scalar lifts is \(\mathcal K\oplus\RR h\), where
\(h=(h_i)_i\). Its restriction to each sufficiently large retained window
is an isomorphism onto the space of lifts on that window.
\end{enumerate}

We check the scope of this invocation. The input at the start of
\cite[Section~8]{Sar} is a stationary ergodic system with separated
parts, finite pair and positive finite edge intensities, a recorded
location for \emph{every} unequal-abscissa pair, and properties
\textup{(i)--(iii)}. These are precisely the conclusions of
Proposition~\ref{prop:stationary}, preserved in the preceding restrictions.
Open slope intervals suffice by taking a smaller rational interval.
The auxiliary marking lemma \cite[Lemma~9.1]{Sar} in that proof uses
the pair formula with both directions of \eqref{eq:rank}. Its
conditioning on a sampled line precedes any further conditioning
on invariant events. We have left heights as auxiliary witnesses,
so the law of the stationary marks is the one required there.

In particular no assumption that individual abscissas have atomless
distribution has been added. Almost surely every \(U_i\) belongs to
\(\supp\mu\) by the pair formula and incidence. Delete from \(\mu\)
all fibres of the countably many atoms of its abscissa marginal.
Almost surely every edge has at least two vertices in the support of
what remains. Two atomic abscissas would violate \textup{(iii)} on a
countable union of null pairs, and the remaining exceptional marks
have zero endpoint intensity by \eqref{eq:prod}. Equation~\eqref{eq:lift}
puts the third vertex in the span of the other two. Since the \(U_i\)
span \(\RR^r\) by independence of the lifts, this verifies the spanning
property used in \cite[Section~9.1]{Sar}.

Call a finite subsystem \emph{rigid} if its vectors span \(\RR^{r+1}\),
all its motions are projective and every endomorphism preserving each
one-dimensional span \(\RR V_i\) is scalar.
Sufficiently large retained windows are rigid.
Indeed, a fixed spanning list exists by the lift-space assertion.
The windows eventually contain that list and fixed paths joining its
vertices. An endomorphism preserving each point span has equal eigenvalues
along an edge, by the unique relation among its three distinct projective
points. Equality propagates along these paths to the spanning list.

Ranks on finite lists and rigidity are measurable stationary data even
though the heights need not be stationary.
By the lift-space assertion, the \(V_i\) represent evaluations on the
full lift space, up to one common change of basis.
A relation among evaluations holds exactly when its coefficient vector
is in the algebraic row span of \eqref{eq:lift}, that is, a finite
linear combination of the equation rows. Indeed, modulo that span,
any nonzero class of finitely supported
coefficients can be extended to a basis of the quotient. Taking the
coordinate functional for that class and evaluating it on the images
of the vertex generators gives a lift violating the proposed relation.
On a finite list the relations are thus obtained by increasing finite
eliminations, which stabilise in finite dimension. Their ranks determine
the dimension of the span of a finite list. The relations themselves
give coordinates in a basis of this span by finite linear algebra.
When the span is full, rigidity can then be tested by linear equations
in these coordinates \cite[end of Section~9]{Sar}.

\subsection{Types and the projection case}

Use the decomposition of \cite[Section~10.1]{Sar}. At each dimension,
starting with the smallest, collect the subspaces \(S\subseteq\RR^r\)
of that dimension with positive remaining measure. The intersection of distinct candidates has smaller dimension.
All its mass has therefore already been removed. There are at most countably many, since for each integer
\(j\ge1\) only finitely many can have mass at least \(1/j\).
Assign their points to them and remove their union before increasing
the dimension. Write \(\mu_S\) for the restriction assigned to \(S\).
It charges no proper subspace of \(S\). The subspace assigned to a
mark is its \emph{type}, with null overlaps settled in any fixed order.
The exceptional null sets contain no vertices almost surely by
\eqref{eq:prod} and incidence. Testing the linear equation
\(U_{i,2}=cU_{i,1}\), with coordinates numbered from one,
shows that each type has either constant or atomless abscissa
\cite[Section~10.1]{Sar}.

Fix a triple of types \(S_1,S_2,S_3\), possibly repeated, with positive
joint selected edge intensity, ordered by the three intervals. Such a
triple exists by countability and positive intensity.
Any two of these spaces span the sum of all three.
Indeed, \eqref{eq:lift} puts the third vertex in their sum.
If the third space were not contained in that sum, the third vertex
would be confined to a proper subspace of its type. The latter has
zero type measure and hence zero endpoint intensity by \eqref{eq:prod},
contradicting the choice of the triple.

\step{A uniform thinning observation}
Each selected line in the lifted projective space contains only finitely
many vertices, counted with multiplicities. Here a lifted point is
the one-dimensional span of \(V_i\) and a lifted line is the projective
line of an edge. Its \emph{occupancy} is the number of vertices whose
vectors lie in that two-dimensional span. Their \((x,h)\)-coordinates
lie on a nonvertical line, hence have bounded height over \([0,1]\).
Property~\textup{(i)} gives finiteness in every bounded height range
by taking a sufficiently large scale. Occupancy is stationary and
measurable by the rank criterion.
If every line used in a finite family contains at most \(B_1\) vertices,
retain one independent uniform representative at each coincident projective
point. Each edge survives with probability at least \(B_1^{-3}\).
Fix a choice attaining the expectation or better and keep one edge per
line. This loses at most another factor \(B_1^3\), since a line contains
at most \(B_1^3\) ordered triples. After isolated vertices are
discarded, points and supporting lines are distinct.

\step{Incomparable types}
If no type contains both others, the types are pairwise incomparable.
Indeed any inclusion would make the sum of that pair equal to the
larger space, which would then contain the third.
Restrict to edges of the fixed types on
lines of occupancy at most \(B_1\), for a fixed \(B_1\) retaining
positive intensity. Spatial averaging and the preceding thinning give
\(\gg R^2\) edges in each sufficiently large dyadic box.
As in the projection in \cite[proof of Lemma~10.2]{Sar}, choose linear
forms \(f,g\) on \(\RR^r\) vanishing on \(S_1,S_2\), respectively,
and nonzero on every actual vertex of the other two types.
The type measures give zero mass to the proper intersections, and a
countable union of proper subspaces of the space of forms has measure zero.
Keep one sign of \(f/g\) on type \(S_3\), losing at most half the edges,
and change a sign so that this ratio is positive.
Project the retained vertices by
\[
          (U,h)\longmapsto
          \left(\frac{f(U)}{f(U)+g(U)},
                \frac{\ell(U,h)}{f(U)+g(U)}\right),
\]
where a generic linear form \(\ell\) separates the finitely many
distinct projective points after the indicated normalisation.
The denominator is nonzero in all three types. Equality of two
normalised ordinates excludes just one proper hyperplane of choices
for \(\ell\). The map preserves collinearity by linearity in
homogeneous coordinates.
Types \(S_1,S_2\) have abscissas \(0,1\), and type \(S_3\) has abscissa
strictly between them. Its point \((s,t)\) prescribes the map
\[
                          p\longmapsto\frac{t-(1-s)p}{s}
\]
between the two outer ordinates. These maps are strictly decreasing,
and the map determines \(s,t\) uniquely. This is representation
\textup{(a)} with injective labels.

\subsection{A containing type and bounded rigid subsystems}

Suppose a type \(S\) contains the other two. It has atomless abscissa,
since a constant abscissa on \(S\) would force that same value on
three separated intervals.
Write \(\widehat S=S\oplus\RR\) for the space including the height
coordinate, and let \(m=\dim\widehat S\).
A projective frame in this space consists of \(m+1\) points such that
every \(m\) representatives are independent.
A set without a frame is contained in at most \(m\) proper subspaces.
In the spanning case take \(m\) independent points of the set as
coordinate vectors. Every other point must have a zero coordinate,
since a point with all coordinates nonzero would complete the frame.
The nonspanning case requires only one proper subspace.

We use the selection argument of \cite[Section~10.2]{Sar}.
Give the vertices of type \(S\) auxiliary colours \(0,1\), unrelated
to the original red and blue parts. For an integer \(M\ge1\) call
a colouring \emph{allowed at \(M\)} if no rigid subsystem on at most
\(M\) vertices contains both a frame of colour \(0\) and a frame of
colour \(1\) in \(\widehat S\). No stationarity of the colouring is required.

\step{The selection and its uniformity}
We shall fix \(M\) once for all subsequent boxes. We need a positive
intensity of edges of the chosen types, each on a lifted line of
occupancy at most \(M\), with the following property. There is a
rigid subsystem on at most \(M\) vertices containing that edge which,
for every colouring allowed at \(M\), contains a frame of every
majority colour. We call this subsystem a witness. For the large \(M\)
we use, every allowed colouring will have a unique majority.
The order of the quantifiers matters. The witness must work for
all the colourings used later in the arithmetic argument.

By \cite[Lemma~10.3]{Sar}, almost surely for each \(\epsilon>0\)
the smaller colour class among vertices of type \(S\) with
\(|h_i|\le H_R\) has proportion at most \(\epsilon\) for all sufficiently
large \(M\) and dyadic \(R\), uniformly over the allowed colourings.
The input to this lemma is the connected system of
\cite[Section~9.1]{Sar} and a containing type of atomless abscissa,
as just verified.
We also need the uniform bound of \cite[equation~(10.1)]{Sar}.
For every fixed \(L>0\),
\begin{equation}\label{eq:nonconc}
  \sup_{H\subsetneq\widehat S}
  \#\{i:\text{type }S,\ |h_i|\le LH_R,\ V_i\in H\}=o_L(R),
\end{equation}
where \(H\) ranges over proper linear subspaces.
Indeed use \eqref{eq:prod} with the indicator of type \(S\) added
as a stationary mark. The limiting measure on this type, in normalised
height coordinates, is \(\mu_S\,dy\). It charges no hyperplane of
\(\widehat S\), by the type property for hyperplanes independent of
height and Fubini's theorem
otherwise. If the estimate failed, enlarge the offending spaces to
hyperplanes, rescale the height and take a converging subsequence of unit
normals. Closed neighbourhoods of the limit hyperplane would have mass
bounded away from zero, a contradiction.

Define the majority by counting ordered pairs located in \(\boxR\)
whose first endpoint has type \(S\) and whose second endpoint lies
in a different abscissa interval. Count the colour at the first
endpoint once per such pair. A colour has the majority if the liminf
of its share along the dyadic scales is strictly larger than \(1/2\).
By \eqref{eq:prod} and spatial averaging the number of pairs divided by
\(R^2\) tends to a constant \(c_1>0\). Translating the box changes \(o(R^2)\) pairs by
comparison with fixed slightly larger and smaller dilates. Thus this
definition is translation invariant.

To see uniqueness and existence, the number \(n_R^*\) of type \(S\)
vertices in \(|h_i|\le H_R\) satisfies
\(n_R^*/R\to 2\mu_S(S)>0\) by \eqref{eq:prod}.
The height windows are eventually nested since \(H_{2R}/H_R\to2\).
For \(\epsilon<1/10\), the larger colour in these height windows
cannot switch on doubling \(R\), since
\((1-\epsilon)n_R^*>\epsilon n_{2R}^*\) eventually.
By \textup{(i)}, all counted pair endpoints lie in
\(|h_i|\le H_{C_3R}\) for a fixed dyadic \(C_3\).
Choose fixed constants \(L_2,L_3>0\) so that there are at most
\(L_2R\) type \(S\) vertices there and each contributes at most
\(L_3R\) pairs.
Indeed \(H_{C_3R}/H_R\to C_3\) and \textup{(i)} bounds the number
of possible partners as well. Choose also \(\epsilon L_2L_3<c_1/8\)
and use the minority estimate at \(C_3R\).
The smaller colour contributes at most \(\epsilon L_2L_3R^2\) pairs,
so the larger colour has pair proportion at least \(3/4\) eventually.

For every \(M\), use the occupancy and witness conditions above to
select edges. At a small \(M\) a colouring without a majority makes
no demand on the witness. This selection is measurable and stationary.
For a proposed witnessing
subsystem, failure of the majority condition is the existence of an
allowed colouring and a colour absent from the subsystem's monochromatic
frames, even though its proportion in the pair count is at least a
rational \(q>1/2\) at all dyadic scales beyond some threshold.
A strict liminf above \(1/2\) is equivalent to such an eventual
bound. Use only scales with nonzero pair count in this test, since
all sufficiently large scales have positive count.
For fixed \(q\) and threshold these are closed conditions on the compact
product of the two-point colour spaces. Existence is equivalent to
satisfiability of every finite subcollection, a countable measurable test.
The selections increase with \(M\) as the colouring restriction strengthens.

To see that they exhaust the chosen edges, fix one edge and take arbitrarily
large retained rigid windows containing it.
Take \(M_R\) at least the maximum of \(R\), the window size and the
occupancy of the fixed edge's line.
The window contains \(\gg R\) vertices of type \(S\), by \eqref{eq:prod}
applied inside \(|h_i|\le H_R/2\) and the omission of only \(o(R)\) vertices.
By the uniform minority estimate, all but \(o(R)\) of its type \(S\)
vertices have the majority colour, uniformly over colourings allowed
at \(M_R\). Indeed for any fixed positive error both \(M_R\) and \(R\)
eventually exceed the thresholds of \cite[Lemma~10.3]{Sar}.
The larger colour is then the one identified by the pair count.
By \eqref{eq:nonconc}, the union of \(m\) proper subspaces contains
only \(o(R)\) vertices there, so the majority vertices contain a frame.
This proves exhaustion. Hence the selection has positive intensity
for sufficiently large \(M\).
Spatial averaging holds simultaneously for these countably many
selections. On that event take \(M\) beyond both the threshold for
the majority condition and the first index giving positive intensity.
Call the selected edges at this \(M\) the \emph{chosen edges}.
Fix a witness for each before considering any particular colouring.

\subsection{A uniform field and unit coefficients}

We give the transition argument of \cite[Section~10.3]{Sar} to track
the dependence on \(M\). It is essential to include \emph{all} rigid
subsystems of size at most \(M\) containing a frame of type \(S\)
in the following list. A constant colouring shows that each chosen witness contains a frame
of type \(S\), so it occurs in this list.

\step{Finitely many coordinate arrays}
Apply \cite[Lemma~10.1]{Sar} with this \(M\) and ambient dimension
\(r+1\). It asserts that, up to one invertible change of coordinates
and individual rescalings of vectors, only finitely many such rigid
systems occur and each has algebraic coordinates. Its three hypotheses
are exactly the spanning, infinitesimal motion and scalar endomorphism
conditions in our definition of rigidity. We use this finiteness for
the entire list, including systems which were not chosen as witnesses.

For each normal form, use every possible basis of \(m\) type \(S\)
vectors as a basis of \(\widehat S\). In that basis record the vectors
of all subsystem points lying in \(\widehat S\). Solving these coordinate
equations uses only field operations. The resulting finite list
of arrays has real algebraic entries. Adjoining all these entries
to \(\QQ\) gives one number field \(K\subset\RR\). In each array include the ratios of
coefficients in the unique dependence on each edge it contains.
The dependence is unique up to scale and involves three nonzero
coefficients, since the edge spans a line and its three abscissas are
distinct. These ratios also belong to \(K\).

Let \(\Sigma\) consist of the finite places where a nonzero minor of
one of these arrays or one of the recorded ratios has nonzero valuation.
This set is finite by factorisation of fractional ideals
\cite[Chapter~3]{Mil}. For a finite place \(\nu\), set
\(\ord_\nu(0)=+\infty\). The elements of nonnegative valuation form
its valuation ring. Reduction means taking residues modulo the ideal of
elements of positive valuation, giving the residue field \(\Bbbk_\nu\).
A vector is \emph{primitive} at \(\nu\) if its entries are in the ring
and at least one is a unit there. Outside \(\Sigma\) every recorded
vector is primitive by the minors of order one, and reduction preserves
all sublist ranks by the other minors.

\step{Transitions to one reference frame}
Fix the array of one witness as a reference chart on \(\widehat S\).
The linear coordinate changes from the other witnesses are initially
real, defined projectively up to a common scalar for each matrix.
We claim that one can represent each transition by a matrix over \(K\)
which, after a scalar adjustment at each finite place outside \(\Sigma\),
is invertible over that valuation ring.

Fix such a place \(\nu\) and a proper linear subspace
\(H\subsetneq\Bbbk_\nu^m\). Colour a type \(S\) vertex \(1\) precisely
when its reference point has a representative in \(K^m\) whose primitive
reduction is outside \(H\). Use colour \(0\) otherwise. Dividing by
a coordinate of minimum valuation makes any nonzero vector over \(K\)
primitive. The reduction is well defined
projectively, since two primitive representatives differ by a local unit.

This colouring is allowed. Indeed, in any rigid subsystem of size at most
\(M\) a frame of colour \(1\) determines the transition over \(K\).
In the local and reference bases given by the first \(m\) frame points,
the transition is diagonal. The last frame point determines the diagonal
entries up to common scale as ratios of corresponding nonzero coordinates.
Every subsystem point in \(\widehat S\) is now defined over \(K\)
in the reference system.
Divide the transition matrix by an entry of minimum valuation, so
it has integral entries and a nonzero reduction \(\overline{\mathsf T}\).
If a frame of colour \(0\) were also present, its local reductions
would span and their images would all lie in \(H\).
To see this, consider an image outside \(H\). It would be nonzero,
so the transformed vector would already be primitive. Its reduction
would put the corresponding vertex in colour \(1\), a contradiction.
Hence \(\operatorname{im}\overline{\mathsf T}\subseteq H\).
The local reductions of the colour \(1\) frame would then all lie in
\(\ker\overline{\mathsf T}\), contradicting their spanning property.

In the reference witness there is no frame of colour \(0\), since its
coordinates are defined over \(K\) and ranks survive reduction.
Its majority property makes colour \(1\) the majority.
Every chosen witness therefore contains a frame of colour \(1\).
There is a finite place outside \(\Sigma\), for one can take a prime
ideal above any rational prime not below \(\Sigma\)
\cite[Chapter~3]{Mil}. Taking \(H=\{0\}\) there gives a transition
over \(K\) for every chosen witness. At each finite place outside
\(\Sigma\) its nonzero reduction is now unique up to a nonzero scalar.
If it were singular, repeat the colouring with \(H\) equal to its
image. The frame of colour \(1\) in this witness would reduce into
its kernel, an impossibility. A nonsingular reduction makes the
determinant a local unit, so the inverse is integral by the cofactor
formula.
This proves the claim, with a separate permissible matrix scaling at
each place.

\step{Simultaneous rescaling of the vertices}
Every vertex of a chosen edge lies in \(\widehat S\) and is defined
over \(K\) in the reference chart, by using its witness. In one finite
box choose a nonzero \(K\)-representative \(v_i\) for each such vertex,
the same on every occurrence. Choose coefficients in \(K^\times\)
with \(\sum_{i\in e}\alpha_{ei}v_i=0\) on each chosen edge \(e\).

Fix a finite place \(\nu\notin\Sigma\) and write
\(w_i=\min_{1\le j\le m}\ord_\nu(v_{i,j})\), with \(v_{i,j}\)
the \(j\)-th coordinate. For one edge write
\(v_i=\lambda_i\mathsf T u_i\), where \(u_i\) is the primitive
representative in its witness, \(\mathsf T\) the locally invertible
transition and \(\lambda_i\in K^\times\). Invertibility after reduction
makes \(\mathsf T u_i\) primitive, so \(w_i=\ord_\nu(\lambda_i)\).
The local relation has coefficients \(\alpha_{ei}\lambda_i\).
Their ratios are units at \(\nu\) by the choice of \(\Sigma\), so
\begin{equation}\label{eq:val}
           \ord_\nu(\alpha_{ei})+w_i
                         \quad\text{is constant over }i\in e .
\end{equation}

In each connected component of the finite family of chosen edges
root a spanning tree of its vertex graph. For a child \(j\) of \(i\), choose a common
edge \(e\) and multiply \(v_j\) by the current ratio
\(\alpha_{ej}/\alpha_{ei}\), updating all incident coefficients inversely.
The two coefficients on \(e\) are now equal.
By \eqref{eq:val} the two values of \(w\) agree simultaneously at all
finite places outside \(\Sigma\). Proceed outwards along the tree,
leaving the parent unchanged. Equation~\eqref{eq:val} is preserved
because scaling a vector and inversely scaling its coefficients
leaves their valuation sum unchanged. Afterwards \(w\) is constant
on each component at every such place.
Applying \eqref{eq:val} to all edges, including those outside the tree,
shows that \(\ord_\nu(\alpha_{ei}/\alpha_{ej})=0\) for \(i,j\in e\)
and all finite \(\nu\notin\Sigma\). Normalising the first coefficient
to one on every edge now gives \eqref{eq:unit}.

Spatial averaging gives \(\gg R^2\) chosen edges in every sufficiently
large dyadic box. Apply the thinning observation with \(B_1=M\).
Distinctness of points and lines is unchanged by passage to the
reference chart, and the unit relations persist under thinning.
We have obtained representation \textup{(b)} with the same \(K,\Sigma\)
for every box.

In either case the retained triples are edges of the original sample,
which belongs to the prescribed full-measure event. Forgetting the
auxiliary marks leaves their finite representations available. This
proves Proposition~\ref{prop:rigid}. The deduction in
Section~\ref{sec:join} now gives Proposition~\ref{prop:extract}, so
the arguments in Sections~1 and~2 complete the proof of
Theorem~\ref{thm:main}.\hfill\(\square\)

\Addresses
\end{document}